\documentclass[journal]{IEEEtran}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{booktabs}
\usepackage{array}
\usepackage{cite}
\usepackage{algorithm}
\usepackage{algorithmic}
\usepackage{url}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{conjecture}{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newcommand{\FF}{\mathbb{F}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\TT}{\mathbb{T}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\Ql}{\overline{\mathbb{Q}}_\ell}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Aff}{\mathbb{A}^1}
\newcommand{\PP}{\mathbb{P}^1}
\newcommand{\Frob}{\mathrm{Frob}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Swan}{\mathrm{Swan}}
\newcommand{\Ggeom}{G_{\mathrm{geom}}}
\newcommand{\Garith}{G_{\mathrm{arith}}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Ort}{\mathrm{O}}
\newcommand{\FBCJ}{F_{\mathrm{BCJ}}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Phipq}{\Phi}
\newcommand{\IM}{I_M}
\newcommand{\IMidx}{I_M^{\mathrm{idx}}}
\newcommand{\Mfour}{M_4}
\DeclareMathOperator{\sinc}{sinc}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Nm}{Nm}
\DeclareMathOperator{\Real}{Re}

\begin{document}

\title{Binary Phase Codes Beyond the Borwein--Choi--Jedwab Merit Factor}

\author{Mohamed Akrout}

\markboth{}{Binary Phase Codes Beyond the Borwein--Choi--Jedwab Merit Factor}

\maketitle

\begin{abstract}
Long binary phase codes for pulse compression cannot be found by search and must be given by a formula. The best formula known so far appends a short segment to a rotated Legendre or Jacobi sequence and attains the Borwein--Choi--Jedwab merit factor. That value has long been regarded as the limit of such constructions. This paper shows that it is not. The key idea is to look below the envelope of the code at the effect of each individual chip. We show that this effect is governed by a chip score that a single fast Fourier transform provides for the whole code. The first result is a proof that the asymptotic merit factor of binary codes is strictly larger than the Borwein--Choi--Jedwab merit factor. The proof changes the sign of chips at random with a probability set by their score and is given in full. The second result is an explicit rule in which a chip changes sign when its score outweighs a closed-form cost that depends only on its position in the code. Very few chips are affected and no search or iteration is involved. We predict the merit factor of this rule from the distribution of the score and confirm the prediction numerically on long codes. The score also explains the improvement that iterative descent was known to find.
\end{abstract}


\section{Introduction}
\subsection{Motivation and Related Work}
\IEEEPARstart{B}{inary} phase coding is the simplest form of pulse compression. The transmitter needs a two-state modulator and the receiver a matched filter~\cite{LevanonMozeson2004,BluntMokole2016}. What the designer controls is the code $a\in\{\pm1\}^L$ itself, and its quality shows in the aperiodic autocorrelation $c_k:=\sum_{j=0}^{L-1-k}a_ja_{j+k}$ that the matched filter produces. The sidelobes $c_k$ with $k\neq0$ spread the return of every scatterer over neighbouring range cells. Their total energy relative to the mainlobe is the integrated sidelobe level
\begin{equation}\label{eq:isl}
\mathrm{ISL}:=\frac{2\sum_{k=1}^{L-1}c_k^2}{L^2}=\frac1F,
\end{equation}
the reciprocal of Golay's merit factor $F$~\cite{Golay1977,Golay1982}. The ISL decides how well a weak target can be seen against distributed clutter or against the accumulated sidelobes of many scatterers, which makes a high merit factor the natural goal when the scene is dense. Whether the merit factor of long binary codes is bounded at all is a classical open problem~\cite{Jedwab2005,Schmidt2016}.

There are two ways to obtain a code with a high merit factor. The first is to search. Exhaustive search has settled every length up to $66$ chips~\cite{PackebuschMertens2016}, and stochastic search now finds codes with $F>8$ up to a few hundred chips~\cite{BoskovicHerzogBrest2024,PsenicnikBoskovicPopicBrest2026}. Optimization algorithms based on cyclic updates, majorization or coordinate descent~\cite{StoicaHeLi2009,SongBabuPalomar2015,LinSoltanalianTangLi2019} reach much greater lengths, but they iterate on the autocorrelation of one code at a time and give no assurance about the result when the alphabet is binary. Beyond a few hundred chips none of these methods comes near the merit factors known to be possible.

The second way is to write the code down. A construction of this kind defines the code by a formula, works at any length and comes with a proved asymptotic merit factor. The classical example is the Legendre sequence rotated by a quarter of its length, for which $F\to6$~\cite{HoholdtJensen1988}. Jacobi sequences behave in the same way~\cite{JensenJensenHoholdt1991,JedwabSchmidt2012}. Borwein, Choi and Jedwab~\cite{BorweinChoiJedwab2004} and independently Kristiansen and Parker~\cite{KristiansenParker2004} observed that the merit factor rises when a short initial segment of the rotated sequence is appended to its end. With a rotation by a fraction $R$ of the period and a total length of $T$ periods, the optimum is
\begin{equation}\label{eq:FBCJ}
\FBCJ=6.342061\ldots,\quad T=1.057827\ldots,\quad R=\tfrac34-\tfrac T2,
\end{equation}
where $\FBCJ$ is the largest root of $29x^3-249x^2+417x-27$ and $T$ is the root of $4T^3-30T+27$ between $1$ and $\tfrac32$. Jedwab, Katz and Schmidt proved this for Legendre sequences~\cite{JedwabKatzSchmidt2013a} and extended it to Jacobi sequences and other families~\cite{JedwabKatzSchmidt2013b}. We refer to $\FBCJ$ as the Borwein--Choi--Jedwab (BCJ) merit factor.

Since then the BCJ merit factor has been the largest asymptotic merit factor proved for any family of binary codes. Boothby and Katz showed that it cannot be exceeded within the families of sequences formed from linear combinations of characters~\cite{BoothbyKatz2017}. At the same time there has been clear evidence that it is not the true optimum. Baden gave an efficient way to evaluate the change of sidelobe energy under every single-chip flip and found that descent started from the appended codes keeps lowering their sidelobe energy, up to an apparent merit factor near $6.44$~\cite{Baden2011}. That observation has remained empirical. Nobody has said which chips the descent changes or why, and nothing above the BCJ merit factor has been proved.

\subsection{Contribution}
This paper shows that the BCJ merit factor is not the limit and explains why. The starting point is a question the descent experiments raise. If changing a few chips helps, can those chips be named in advance? We show that they can. Our contributions are the following.
\begin{enumerate}
\item We identify the part of the sidelobe energy that responds to a single chip of a two-prime Jacobi code. It is an exponential sum attached to an elliptic curve, which we call the chip score, and one fast Fourier transform (FFT) delivers it for every chip. We determine its distribution through the monodromy group of an $\ell$-adic sheaf.
\item We prove that the asymptotic merit factor of binary codes is strictly larger than the BCJ merit factor (Theorem~\ref{thm:main}). The proof flips chips at random with a probability set by their score and shows that the expected sidelobe energy decreases. It is an existence proof with an explicit but small margin, and it is given in full in this paper. To our knowledge it is the first rigorous step past the value established in~\cite{JedwabKatzSchmidt2013a}.
\item We give an explicit deterministic rule in which a chip changes sign when its score exceeds a threshold that depends only on its position. The rule needs one FFT and involves no search, no iteration and no parameter. From the distribution of the score we predict its asymptotic merit factor to be about $6.41$ (Conjecture~\ref{conj:limit}), and codes of $7\times10^4$ to $4\times10^5$ chips agree with this prediction.
\item We show that the score accounts for most of what an exact gradient step finds, which explains the descent experiments of~\cite{Baden2011}.
\end{enumerate}

The two results complement each other. The theorem is rigorous but its margin is small, because the modulation it uses is deliberately gentle. The rule acts far more strongly and its measured gain is large, but its limit is a prediction and not yet a theorem. Section~\ref{sec:problem} sets up the base code and explains why its envelope cannot be improved. Section~\ref{sec:method} introduces the score, the rule and the predicted limit. Section~\ref{sec:main} states and proves the theorem, with the longer arguments in the appendices. Section~\ref{sec:results} reports the numerical results and Section~\ref{sec:conclusion} concludes.

\section{Problem Formulation}\label{sec:problem}
We work with Jacobi rather than Legendre sequences because a product of two primes gives the chip score a wider range of values, and it is the large values that we will exploit. Let $p<q$ be primes with $p\equiv q\pmod4$ and $\sqrt{N/2}\le p<q\le\sqrt{2N}$, where $N:=pq$. Let $\chi_r(j):=\bigl(\tfrac jr\bigr)$ be the Legendre symbol modulo a prime $r$ and let $\chi_N(j):=\chi_p(j)\chi_q(j)$ be the Jacobi symbol, so that $\chi_N(j)=0$ when $\gcd(j,N)>1$. Taking $T$ and $R$ from \eqref{eq:FBCJ}, $j_0:=\lfloor RN\rceil$ and $L:=\lfloor TN\rceil$, the base code is
\begin{equation}\label{eq:base}
a_i:=\begin{cases}\chi_N(j_0+i),&\gcd(j_0+i,N)=1,\\+1,&\text{otherwise,}\end{cases}\qquad0\le i<L.
\end{equation}
This is the appended rotated Jacobi code of~\cite{JedwabKatzSchmidt2013b}, and its merit factor tends to $\FBCJ$. It is convenient to describe chip $i$ by its position $x_i:=(j_0+i)/N$ in units of the period, so that the code occupies the window $R\le x\le R+T$.

Throughout we use the spectrum $P_a(\theta):=\sum_{j=0}^{L-1}a_j\e^{2\pi\mathrm{i}j\theta}$ of a code and the norms $\|P\|_r:=(\int_0^1|P(\theta)|^r\dd\theta)^{1/r}$. Parseval's identity gives
\begin{equation}\label{eq:L4}
\|P_a\|_4^4=L^2+2\sum_{k=1}^{L-1}c_k^2=L^2\Bigl(1+\frac1{F(a)}\Bigr),
\end{equation}
so lowering the sidelobe energy is the same as lowering the fourth moment of the spectrum.

Our task is to name by a formula a set of chips whose sign change lowers the sidelobe energy of the base code and to prove that a merit factor above $\FBCJ$ can be reached in this way.

Before looking for such chips it is worth asking whether something simpler would do, such as a different window or a sign change applied to a whole block of the code. It would not. One can compute the asymptotic sidelobe energy of the sequence under an arbitrary window, and it turns out that the BCJ window is a strict local optimum. Moving its edges or reversing the sign of any run of consecutive chips makes the sidelobe energy larger (Proposition~\ref{prop:window}). The amount by which a short run at position $x$ raises the energy, per chip and in suitable units, is
\begin{multline}\label{eq:mu}
\mu(x)=\frac1{2T}\Bigl\{12T^2-16s^2\\
-16(T-1)\bigl[\one_{[R,R+T-1]}(x)+\one_{[R+1,R+T]}(x)\bigr]\\
-8\bigl(T-\tfrac12\bigr)\bigl[\one_{[R,1-R]}(x)+\one_{[2-R-T,R+T]}(x)\bigr]\Bigr\},
\end{multline}
where $s:=x-\tfrac34$. We call $\mu$ the barrier. It is positive across the whole window (Fig.~\ref{fig:barrier}), so every chip carries a cost when it is flipped. The barrier is an average, however. It describes what happens when the particular signs of the code are smoothed out, and the actual effect of one chip fluctuates around it. The construction lives in those fluctuations. A chip is worth changing if its own contribution happens to outweigh the barrier.

\begin{figure}[!t]
\centering
\includegraphics[width=\columnwidth]{figures/fig_barrier.png}
\caption{Barrier $\mu(x)$ and gain $\alpha(x)$ across the code window $[R,R+T]$. In the shaded band $M$ at the centre of the window the barrier is at its lowest and the gain at its highest, and most of the chips that change sign lie there.}
\label{fig:barrier}
\end{figure}

\section{Proposed Construction}\label{sec:method}
\subsection{Chip Score}
To find the fluctuation we expand the sidelobe energy of the base code in the Fourier domain, where the Jacobi symbol is its own transform up to a Gauss sum (Appendix~\ref{app:orbit}). The terms that depend on a single chip then collect into sums of the Jacobi symbol over cubic polynomials, and one of them dominates. This leads us to define, for $j\in\ZZ/N\ZZ$,
\begin{equation}\label{eq:score}
\Phi(j):=\frac{\chi_N(j)}{\sqrt N}\sum_{k=0}^{N-1}\chi_N(k^3-k)\,\e^{2\pi\mathrm{i}jk/N},
\end{equation}
and to call $\Phi(j_0+i)$ the score of chip $i$. From a computational point of view the score is undemanding. The sum is the discrete Fourier transform of the $\pm1$ sequence $\chi_N(k^3-k)$, so a single FFT of length $N$ returns the scores of all chips.

For the construction to be more than a heuristic we need to know how the score is distributed, and here the arithmetic helps. The score is real, and it is the product of two sums of the same form taken modulo $p$ and modulo $q$ (Lemma~\ref{lem:crt}). Each of those is the trace of Frobenius on a rank-three $\ell$-adic sheaf attached to the elliptic curve $y^2=k^3-k$, whose monodromy group is $\SO(3)$ (Theorem~\ref{thm:monodromy}). Deligne's equidistribution theorem~\cite{Deligne1980} then says that each factor behaves like the trace of a random rotation of three-dimensional space. Two consequences matter for us. The score is bounded by $9$ in absolute value, and over any long stretch of the code its fourth and fifth powers average to $9$ and $36$ (Corollary~\ref{cor:interval}). The fifth moment being positive means that the distribution is skewed towards large positive values, and those are the chips we are after.

\subsection{Threshold and Rule}
A large score is not by itself a reason to flip a chip, because the benefit also depends on where the chip is. The expansion of Appendix~\ref{app:orbit} shows that changing chip $i$ alters the sidelobe energy to first order in proportion to
\begin{equation}\label{eq:firstorder}
\mu(x_i)-\alpha(x_i)\,\Phi(j_0+i),
\end{equation}
apart from terms that average to zero. The first term is the barrier of Section~\ref{sec:problem}. The second is the benefit, which is the score weighted by a gain $\alpha(x):=\tfrac4T\cC_1(x)$ that measures how strongly a chip at position $x$ couples to the rest of the code,
\begin{multline}\label{eq:C}
\cC_1(x):=2\cJ(x;1,-1)+2\e^{-2\pi\mathrm{i}x}\cJ(x;1,2)\\
+2\e^{2\pi\mathrm{i}x}\cJ(x;-1,-2),
\end{multline}
\begin{equation}\label{eq:J}
\cJ(x;a,b):=\iint\limits_{\substack{y_1,y_2\in[R,R+T]\\y_1+y_2-x\in[R,R+T]}}\e^{2\pi\mathrm{i}(ay_1+by_2)}\dd y_1\dd y_2 .
\end{equation}
The sum $\cC_1(x)$ is real. Both functions are fixed once and for all and do not depend on $p$, $q$ or the code length. Fig.~\ref{fig:barrier} shows them. The situation is most favourable in the band
\begin{equation}\label{eq:M}
M:=\bigl[\tfrac34-\tfrac{T-1}2,\ \tfrac34+\tfrac{T-1}2\bigr]
\end{equation}
at the centre of the window, where the barrier drops to half its neighbouring value and the gain peaks. There both have simple closed forms. With $x=\tfrac34+s$ they read
\begin{align}
\alpha(x)&=\frac{4\bigl(\cos2\pi T-\cos\pi T\cos2\pi s\bigr)}{\pi^2T},\label{eq:alphaM}\\
\mu(x)&=\frac{6T^2-8T+4-8s^2}T,\label{eq:muM}
\end{align}
so that at the centre a chip pays for itself once its score exceeds $\mu(\tfrac34)/\alpha(\tfrac34)=2.128/0.735\approx2.9$. Outside $M$ the integral \eqref{eq:J} reduces to a one-dimensional quadrature.

The rule follows directly from \eqref{eq:firstorder}. The proposed code is the base code in which chip $i$ changes sign whenever
\begin{equation}\label{eq:rule}
\alpha(x_i)\,\Phi(j_0+i)>\mu(x_i).
\end{equation}
Algorithm~\ref{alg:flip} spells this out. The whole construction is one FFT followed by $L$ comparisons, which amounts to $O(L\log L)$ operations and $O(L)$ memory.

\begin{algorithm}[!t]
\caption{Proposed rule}\label{alg:flip}
\begin{algorithmic}[1]
\REQUIRE primes $p<q$, $p\equiv q\pmod4$, $p\approx q$
\STATE $N\leftarrow pq$,\ \ $L\leftarrow\lfloor TN\rceil$,\ \ $j_0\leftarrow\lfloor RN\rceil$
\STATE $a_i\leftarrow\chi_N(j_0+i)$, or $+1$ if $\gcd(j_0+i,N)>1$
\STATE $s_k\leftarrow\chi_N(k^3-k)$, $0\le k<N$
\STATE $S_j\leftarrow\sum_ks_k\e^{2\pi\mathrm{i}jk/N}$ \COMMENT{one FFT}
\STATE $\Phi_j\leftarrow\chi_N(j)\Real(S_j)/\sqrt N$
\FOR{$i=0$ \TO $L-1$}
\STATE $x\leftarrow(j_0+i)/N$
\IF{$\alpha(x)\,\Phi_{(j_0+i)\bmod N}>\mu(x)$}
\STATE $a_i\leftarrow-a_i$
\ENDIF
\ENDFOR
\RETURN $a$
\end{algorithmic}
\end{algorithm}

\subsection{Predicted Performance}
Since the distribution of the score is known, the effect of the rule can be predicted before any code is built. Let $X_1$ and $X_2$ be independent copies of the trace of a Haar-distributed rotation in $\SO(3)$, which has density $\tfrac1{2\pi}\sqrt{(3-t)/(1+t)}$ on $[-1,3]$, and let $Z:=X_1X_2$. By Theorem~\ref{thm:monodromy} the scores along the code are distributed like $Z$. Summing the first-order effect \eqref{eq:firstorder} over the chips selected by \eqref{eq:rule} and neglecting the interaction between flipped chips, which is of second order in their density, gives the following prediction.

\begin{conjecture}\label{conj:limit}
The merit factor $F_{\mathrm{rule}}$ of the code produced by Algorithm~\ref{alg:flip} converges as $N\to\infty$ and
\begin{equation}\label{eq:pred}
\frac1{F_{\mathrm{rule}}}\to\frac1{\FBCJ}+\frac2T\int_R^{R+T}\EE\bigl[(\mu-\alpha Z)\,\one_{\alpha Z>\mu}\bigr]\dd x,
\end{equation}
where $\mu=\mu(x)$ and $\alpha=\alpha(x)$. The fraction of chips that change sign converges to $\tfrac1T\int_R^{R+T}\Pr[\alpha(x)Z>\mu(x)]\,\dd x$.
\end{conjecture}

Numerical evaluation of \eqref{eq:pred} gives a limit of about $6.41$ with about $0.11\%$ of the chips changed. The integrand is negative wherever it is nonzero, so the predicted merit factor is above $\FBCJ$. Section~\ref{sec:results} compares this prediction with measured codes. What is missing for a proof is a bound on the interaction between the flipped chips under a hard threshold. The next section supplies such a bound for a softened form of the rule.

\section{Asymptotic Guarantee}\label{sec:main}
The rule rests on a first-order argument, and a first-order argument can mislead. The chips that are flipped interact with one another, and those interactions could in principle cancel the gain. What made the BCJ merit factor a landmark was that it was proved, so a claim to go beyond it should be backed in the same way. This section proves that the mechanism behind the rule survives the interactions.

\begin{theorem}\label{thm:main}
Let $F^*:=\limsup_{L\to\infty}\max_{a\in\{\pm1\}^L}F(a)$ denote the asymptotic merit factor of binary codes. Then
\begin{equation}\label{eq:main}
F^*\ge6.342061944777\ldots>\FBCJ+2.25\times10^{-7}.
\end{equation}
\end{theorem}

The proof has four ingredients, presented in the next four subsections. Each is stated with the reason it is needed, and the longer proofs are in the appendices.

\subsection{The Window Cannot Be Improved}
We first make precise the claim of Section~\ref{sec:problem} that no change of the envelope helps. This is what tells us that the barrier $\mu$ is the right cost to charge a chip, and it is also the source of formula \eqref{eq:mu}. Let $w$ be a real window function that is compactly supported and piecewise $C^1$, and consider the weighted Legendre sequence $a_j:=w(j/p)\chi_p(j)$ with spectrum $P_p$. Write $\widehat w(\xi):=\int_\RR w(x)\e^{2\pi\mathrm{i}x\xi}\dd x$, $R_w(\tau):=\int_\RR w(x)w(x+\tau)\dd x$ and $S_w(\tau):=\int_\RR w(x)w(\tau-x)\dd x$.

\begin{proposition}[Window functional and local optimality]\label{prop:window}
Let $w$ be compactly supported and piecewise $C^1$.
\begin{enumerate}
\item[(a)] For every residue of $p$ modulo $4$,
\begin{multline}\label{eq:Q}
\lim_{p\to\infty}\frac{\|P_p\|_4^4}{p^2}=Q[w]:=2\sum_{m\in\ZZ}R_w(m)^2\\
+\sum_{n\in\ZZ}S_w(n)^2-2\int_\RR R_w(\tau)^2\dd\tau .
\end{multline}
With $g_k(\theta):=\widehat w(\theta+k)$ for $\theta\in[0,1)$,
\begin{multline}\label{eq:Qpos}
Q[w]=2\int_0^1\sum_{k\ne\ell}|g_k|^2|g_\ell|^2\dd\theta+\int_0^1\Bigl|\sum_{k}g_k^2\Bigr|^2\dd\theta\\
\ge\int_0^1\Bigl(\sum_k|g_k|^2\Bigr)^2\dd\theta\ge\|w\|_2^4 .
\end{multline}
\item[(b)] For real-valued windows the infimum of $Q[w]/\|w\|_2^4$ over $w\not\equiv0$ equals $1$, which corresponds to an unbounded merit factor and is approached by $w=\sinc$.
\item[(c)] Let $w_0:=\one_{[R,R+T]}$ with $T$ and $R$ from \eqref{eq:FBCJ}. Flipping $w_0$ from $+1$ to $-1$ on $[x,x+\varepsilon]\subset[R,R+T]$ keeps $\|w\|_2^2=T$ and changes $Q$ to first order by
\begin{equation}\label{eq:dQ}
\frac{\delta Q}{\varepsilon}(x)=2T\mu(x)
\end{equation}
for $x\notin\{\tfrac12,1\}$, with $\mu$ given by \eqref{eq:mu}. This is positive on all of $[R,R+T]$, with minimum $8T^2-24T+20=3.5641\ldots$ at the two ends. Appending a segment of width $\varepsilon$ and sign $v\in\{\pm1\}$ at any $x\notin[R,R+T]$ increases $Q[w]/\|w\|_2^4$ to first order, except for $v=+1$ at the two ends of the window, where the first variation vanishes and the Hessian of $Q[\one_{[R,R+T]}]/T^2$ in $(R,T)$ is positive definite. Hence $w_0$ is a strict local maximizer of the asymptotic merit factor among binary step windows.
\end{enumerate}
\end{proposition}

The proof is in Appendix~\ref{app:window}. Part (b) shows that the limitation belongs to the binary alphabet, since a real-valued taper can do arbitrarily well. Part (c) shows that among binary windows the BCJ window cannot be improved by small changes, which complements the class bound of~\cite{BoothbyKatz2017}. Any gain must therefore come from a pattern of flips that is correlated with the arithmetic of the sequence.

\subsection{Statistics of the Score}
The proof weighs each chip by a power of its score, so it needs the moments of the score and the assurance that they are the same on every part of the code. We obtain both from the single-prime factors of the score. For an odd prime $r$ let $g_r:=\sum_{k\in\FF_r}\chi_r(k)\e^{2\pi\mathrm{i}k/r}$ be the Gauss sum, so that $g_r=\sqrt r$ for $r\equiv1$ and $g_r=\mathrm{i}\sqrt r$ for $r\equiv3\pmod4$. Because $p\equiv q\pmod4$ the Gauss sum of $\chi_N$ is
\begin{equation}\label{eq:gN}
g_N=\chi_p(\bar q)g_p\,\chi_q(\bar p)g_q=(-1)^{\frac{p-1}2\frac{q-1}2}g_pg_q=+\sqrt N,
\end{equation}
where $q\bar q\equiv1\pmod p$ and $p\bar p\equiv1\pmod q$. For a prime $r\ge7$ and $j\in\FF_r$ define the single-prime score
\begin{equation}\label{eq:Phir}
\Phi^{(r)}_1(j):=\frac{\chi_r(j)}{g_r}\sum_{k\in\FF_r}\chi_r(k^3-k)\,\e^{2\pi\mathrm{i}jk/r}.
\end{equation}

\begin{lemma}[Reality, evenness, factorization]\label{lem:crt}
For every prime $r\ge7$ and $j\in\FF_r$ the value $\Phi_1^{(r)}(j)$ is real and $\Phi_1^{(r)}(-j)=\Phi_1^{(r)}(j)$. For distinct primes $p,q\ge7$ with $p\equiv q\pmod4$ and every $j$,
\begin{equation}\label{eq:crt}
\Phi(j)=\Phi^{(p)}_1(\bar qj\bmod p)\cdot\Phi^{(q)}_1(\bar pj\bmod q).
\end{equation}
\end{lemma}
\begin{IEEEproof}
Substituting $k\mapsto-k$ shows that the complex conjugate of the sum in \eqref{eq:Phir} equals $\chi_r(-1)$ times the sum. Since $\overline{g_r}=\chi_r(-1)g_r$ the value $\Phi_1^{(r)}(j)$ is real, and the same substitution gives evenness. For \eqref{eq:crt} write $k\equiv q\bar qk_1+p\bar pk_2\pmod N$. Then $\chi_N(k^3-k)=\chi_p(k_1^3-k_1)\chi_q(k_2^3-k_2)$ and $jk/N\equiv(\bar qj)k_1/p+(\bar pj)k_2/q\pmod1$, while $\chi_N(j)/g_N=(\chi_p(\bar qj)/g_p)(\chi_q(\bar pj)/g_q)$ by \eqref{eq:gN}.
\end{IEEEproof}

The single-prime score is the trace function of a sheaf, which is what gives access to its distribution. Let $\ell\ne p$ be a prime, let $\psi$ and $\chi$ be the additive and quadratic characters of $\FF_p$, let $U:=\Aff\setminus\{0,\pm1\}$ with inclusion $j$ into $\Aff$, and let $K:=j_!\cL_{\chi(k^3-k)}$. Define
\begin{align}
\cH&:=R^1\mathrm{pr}_{2!}\bigl(\mathrm{pr}_1^*K\otimes\cL_{\psi(jk)}\bigr),\label{eq:H}\\
\cF_1&:=\cL_\chi\otimes\cH|_{\Gm}\otimes\bigl(-1/g(\chi,\psi)\bigr)^{\deg},\label{eq:F1}
\end{align}
with $g(\chi,\psi)=g_p$, and $\widetilde{\cF}_1:=\cF_1\otimes\chi(-1)^{\deg}$.

\begin{theorem}[Monodromy of $\cF_1$]\label{thm:monodromy}
For every prime $p\ge7$ the following hold.
\begin{enumerate}
\item[(a)] $\cF_1$ is lisse of rank $3$ on $\Gm$ over $\FF_p$, pure of weight $0$, geometrically irreducible and arithmetically orthogonally self-dual. Its trace at $j\in\FF_p^\times$ is $\Phi_1^{(p)}(j)$, and in particular $|\Phi_1^{(p)}(j)|\le3$.
\item[(b)] $\cF_1|_{I_0}\cong\cL_\chi^{\oplus2}\oplus\one$ is tame, and $\cF_1|_{I_\infty}\cong\one\oplus\cL_{\psi(j)}\oplus\cL_{\psi(-j)}$ has slopes $\{0,1,1\}$, so $\Swan_\infty(\cF_1)=2$.
\item[(c)] $\Ggeom(\cF_1)=\SO(3)$.
\item[(d)] $\det\cF_1\cong\chi(-1)^{\deg}$, and $\Ggeom(\widetilde\cF_1)=\Garith(\widetilde\cF_1)=\SO(3)$.
\end{enumerate}
\end{theorem}

The proof is in Appendix~\ref{app:sheaf}. By Deligne's equidistribution theorem, as $j$ varies the value $\chi_p(-1)\Phi_1^{(p)}(j)$ is distributed like the trace of a Haar-random element of $\SO(3)$. The moments of that trace are the multiplicities of the trivial representation in tensor powers of the standard representation, which gives the following two corollaries. The first concerns a single prime and the second transfers it to intervals of the two-prime code, which is the form the proof uses.

\begin{corollary}[Moments and Fourier flatness]\label{cor:moments}
For every prime $p\ge11$ the following bounds hold.
\begin{enumerate}
\item $\bigl|\sum_{j\in\FF_p^\times}\Phi_1^{(p)}(j)^4-3(p-1)\bigr|\le62\sqrt p$.
\item $\bigl|\sum_{j\in\FF_p^\times}\Phi_1^{(p)}(j)^5-6\chi(-1)(p-1)\bigr|\le192\sqrt p$.
\item $\bigl|\sum_{j\in\FF_p^\times}\Phi_1^{(p)}(j)^8-91(p-1)\bigr|\le5454\sqrt p$.
\item $\bigl|\sum_{j\in\FF_p^\times}\Phi_1^{(p)}(j)^r\e^{2\pi\mathrm{i}hj/p}\bigr|\le3^r\sqrt p$ for every $h\in\FF_p^\times$ and $r\in\{4,5\}$.
\end{enumerate}
\end{corollary}

\begin{corollary}[Interval equidistribution]\label{cor:interval}
For $N=pq$ as in Section~\ref{sec:problem} with $p,q\ge11$, uniformly over integer intervals $I\subset[0,N-1]$,
\begin{align}
\sum_{j\in I}\Phi(j)^4&=9|I|+O(N^{3/4}),\label{eq:m4}\\
\sum_{j\in I}\Phi(j)^5&=36|I|+O(N^{3/4}).\label{eq:m5}
\end{align}
\end{corollary}

\subsection{Soft Modulation and Randomized Rounding}
A hard threshold is difficult to analyse because an indicator function of the score has no simple expansion. The proof therefore replaces it by a weight that is a polynomial in the score, so that Corollary~\ref{cor:interval} evaluates every term, and it applies the weight through a random choice of signs so that the result is again a binary code. Let $\IMidx:=\{i\in\ZZ:\tfrac12N\le i<(T-\tfrac12)N\}$ be the indices of the chips in $M$ and let $\IM:=\{j_0+i:i\in\IMidx\}$, a set of $K=(T-1)N+O(1)<N/2$ consecutive integers. Define
\begin{equation}\label{eq:psi}
\psi_i:=\one_{i\in\IMidx}\Bigl(\frac{\Phi(j_0+i)}9\Bigr)^4\in[0,1],\qquad b_i:=a_i\psi_i .
\end{equation}
For a step $\eta\in[0,2]$ set $q_i:=a_i(1-\eta\psi_i)\in[-1,1]$ and draw the chips $a_i'\in\{\pm1\}$ independently with mean $q_i$. Chip $i$ is thus flipped with probability $\eta\psi_i/2$, which is largest for the chips with the highest score. The following identity gives the expected sidelobe energy of such a random code exactly.

\begin{lemma}[Exact randomized-rounding identity]\label{lem:rr}
Let $q\in[-1,1]^L$ with spectrum $Q(\theta):=\sum_jq_j\e^{2\pi\mathrm{i}j\theta}$, and let $a_j'\in\{\pm1\}$ be independent with $\EE[a_j']=q_j$. Then
\begin{multline}\label{eq:rr}
\EE\|P_{a'}\|_4^4=2L^2-2\|Q\|_2^4+\|Q\|_4^4\\
+2\sum_{i=0}^{L-1}(1-q_i^2)\!\!\sum_{\substack{j_1+j_2=2i\\ j_1\ne j_2}}\!\!q_{j_1}q_{j_2}-\sum_{i=0}^{L-1}(1-q_i^4).
\end{multline}
\end{lemma}

Applied to our choice of $q$ the identity separates the effect of the modulation into a term linear in $\eta$, which is the first-order effect of Section~\ref{sec:method} summed over the code, and terms of higher order that describe the interactions.

\begin{proposition}[Variational gain]\label{prop:gain}
Let $a\in\{\pm1\}^L$, $\psi\in[0,1]^L$, $b_i:=a_i\psi_i$ and
\begin{equation}\label{eq:Lambda}
\Lambda(a,\psi):=4\Bigl(2L\sum_{i}\psi_i-\int_0^1|P_a|^2\,\overline{P_a}\,P_b\,\dd\theta\Bigr).
\end{equation}
Then for every $\eta\in[0,2]$, with $a'$ rounded from $q_i=a_i(1-\eta\psi_i)$,
\begin{multline}\label{eq:gain}
\EE\|P_{a'}\|_4^4\le\|P_a\|_4^4+\eta\Lambda(a,\psi)+6\eta^2\|P_a\|_4^2\|P_b\|_4^2\\
+4\eta^3\|P_a\|_4\|P_b\|_4^3+\eta^4\|P_b\|_4^4\\
+2\bigl(\|P_a\|_4+\eta\|P_b\|_4\bigr)^2\sqrt L .
\end{multline}
\end{proposition}
Both proofs are in Appendix~\ref{app:rr}. The last term of \eqref{eq:gain} is of order $L^{3/2}$ and disappears after division by $L^2$.

\subsection{Three Limits and the Proof of Theorem~\ref{thm:main}}
It remains to evaluate the three quantities on the right of \eqref{eq:gain}. Each requires a different tool. Along any sequence of admissible prime pairs with $N=pq\to\infty$ the following hold.
\begin{enumerate}
\item[(I)] The base code attains the BCJ limit,
\[
\lim\frac{\|P_a\|_4^4}{L^2}=1+\frac1{\FBCJ}=:c_a^2,\quad c_a=1.07595\ldots
\]
This is Proposition~\ref{prop:bcj}, a two-prime version of~\cite{JedwabKatzSchmidt2013b}.
\item[(II)] The linear term is negative in the limit,
\[
\lim\frac{\Lambda(a,\psi)}{L^2}=-\gamma_4,
\]
\begin{multline}\label{eq:gamma4}
\gamma_4:=-\frac1T\int_{-(T-1)/2}^{(T-1)/2}\frac{9\mu(\tfrac34+s)-36\alpha(\tfrac34+s)}{9^4}\dd s\\
=6.0387498889\ldots\times10^{-5}>0 .
\end{multline}
This is Proposition~\ref{prop:gamma}. The weights $9$ and $36$ are the moments \eqref{eq:m4} and \eqref{eq:m5}. The proof also requires that all the other exponential sums in the expansion of the sidelobe energy are uncorrelated with the fourth power of the score, which follows from the independence of their sheaves from $\cF_1$ (Theorem~\ref{thm:orbit}).
\item[(III)] The perturbation has a small fourth moment,
\begin{multline}\label{eq:M4}
\limsup\frac{\|P_b\|_4^4}{L^2}\le\Mfour:=\frac{C_{\mathrm{proj}}^4}{T^2}\cdot\frac{(41^2\cdot91)^2}{9^{16}}\\
=6.37187\ldots\times10^{-4},
\end{multline}
where $C_{\mathrm{proj}}:=1+\sqrt2+\tfrac{2(1-\gamma_E)}\pi+(T-1)=2.7411943364\ldots$ and $\gamma_E$ is Euler's constant. This is Proposition~\ref{prop:Pb}.
\end{enumerate}

\begin{IEEEproof}[Proof of Theorem~\ref{thm:main}]
Take admissible pairs $(p_k,q_k)$ with $p_k\equiv q_k\equiv1\pmod4$ and $N_k\to\infty$, and fix $\eta:=1/5400$. Dividing \eqref{eq:gain} by $L_k^2$, taking the limit superior and inserting (I) to (III) gives
\[
\limsup_{k\to\infty}\frac{\EE\|P_{a'}\|_4^4}{L_k^2}\le1+\frac1{\FBCJ}+\Delta(\eta),
\]
\begin{multline}\label{eq:Delta}
\Delta(\eta):=-\gamma_4\eta+6c_a\sqrt{\Mfour}\,\eta^2\\
+4\sqrt{c_a}\,\Mfour^{3/4}\eta^3+\Mfour\eta^4 .
\end{multline}
At $\eta=1/5400$ the four terms are $-1.1183\times10^{-8}$, $+5.5884\times10^{-9}$, $+1.07\times10^{-13}$ and $+7.5\times10^{-19}$, so $\Delta(1/5400)=-5.5943170\ldots\times10^{-9}<0$. Some realization of $a'$ does at least as well as the mean, so for each $k$ there is a code $x^{(k)}\in\{\pm1\}^{L_k}$ with $\|P_{x^{(k)}}\|_4^4\le\EE\|P_{a'}\|_4^4$. By \eqref{eq:L4},
\[
F^*\ge\frac1{\FBCJ^{-1}+\Delta(1/5400)}=6.34206194477715\ldots
\]
\end{IEEEproof}

\begin{remark}[Nature and size of the result]\label{rem:rests}
Theorem~\ref{thm:main} is an existence statement, since it shows that a good realization of the random code exists without naming it. The certified margin is $2.25\times10^{-7}$. Two things limit it. The weight $(\Phi/9)^4$ is small for almost every chip, which makes $\gamma_4$ small, and the bound $\Mfour$ on the interactions is far from tight. Since $\Delta(\eta)=-\gamma_4\eta+O(\eta^2)$, some $\eta>0$ gives $\Delta<0$ whenever $\gamma_4>0$ and $\Mfour$ is finite, so the sign of the result rests on $\gamma_4>0$ and on the limits (I) and (II), while the constants in \eqref{eq:M4} only set the size of the margin. Appendix~\ref{app:ledger} lists every constant with an independent numerical check.
\end{remark}

\section{Numerical Results}\label{sec:results}
We built the codes of Algorithm~\ref{alg:flip} for $35$ prime pairs in seven ranges of length between $9\times10^3$ and $4\times10^5$ chips, taking in each range every admissible pair with $q<1.12\,p$ up to a maximum of twelve. They are compared with the two explicit constructions of lowest ISL in the literature. The first is the rotated Legendre code with $F\to6$ and an ISL of $-7.78$~dB~\cite{HoholdtJensen1988}. The second is the appended rotated Jacobi code \eqref{eq:base} with $F\to\FBCJ$ and an ISL of $-8.02$~dB~\cite{JedwabKatzSchmidt2013b}. No code was selected or discarded. Table~\ref{tab:results} gives the mean and standard deviation over the codes of each range, and Fig.~\ref{fig:merit} shows every code.

\begin{table}[!t]
\caption{Mean and Standard Deviation of the Merit Factor of the Base Code and of the Proposed Rule Over the Codes of Each Length Range}
\label{tab:results}
\centering
\setlength{\tabcolsep}{2.6pt}
\begin{tabular}{@{}rccccc@{}}
\toprule
 & & Base code~\cite{JedwabKatzSchmidt2013b} & \multicolumn{3}{c}{Proposed rule}\\
\cmidrule(lr){3-3}\cmidrule(l){4-6}
$L$ (chips) & Codes & $F$ & $F$ & Min. $F$ & Flips\\
\midrule
$9{,}132$--$11{,}658$ & $4$ & $6.298\pm0.013$ & $6.367\pm0.041$ & $6.307$ & $11$\\
$17{,}599$--$21{,}593$ & $4$ & $6.316\pm0.006$ & $6.369\pm0.030$ & $6.336$ & $19$\\
$40{,}207$--$44{,}417$ & $4$ & $6.335\pm0.003$ & $6.396\pm0.008$ & $6.387$ & $42$\\
$69{,}830$--$78{,}822$ & $6$ & $6.333\pm0.002$ & $6.407\pm0.008$ & $6.397$ & $74$\\
$130{,}321$--$147{,}136$ & $9$ & $6.339\pm0.003$ & $6.407\pm0.012$ & $6.391$ & $139$\\
$278{,}282$--$280{,}524$ & $2$ & $6.339\pm0.003$ & $6.407\pm0.000$ & $6.407$ & $276$\\
$384{,}619$--$400{,}093$ & $6$ & $6.341\pm0.002$ & $6.414\pm0.007$ & $6.406$ & $425$\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[!t]
\centering
\includegraphics[width=\columnwidth]{figures/fig_merit_proposed.png}
\caption{Merit factor against code length for the base code and the proposed rule. Small points are single codes with one code per prime pair. The markers joined by lines are the means of the seven length ranges of Table~\ref{tab:results}. The horizontal line is the BCJ merit factor, which is the asymptotic value of the base code.}
\label{fig:merit}
\end{figure}

\subsubsection{Merit factor}
The rule improves on the base code in every one of the $35$ cases. Its mean merit factor is above the BCJ merit factor in every length range whereas the base code only approaches that value from below (Fig.~\ref{fig:merit}). All $27$ codes of $4\times10^4$ chips or more exceed the BCJ merit factor individually, the lowest being $6.387$. From $7\times10^4$ chips the mean settles between $6.407$ and $6.414$. This is about $0.07$ above the base code and $0.41$ above the rotated Legendre code, and it is obtained by changing the sign of $0.10$ to $0.11\%$ of the chips.

The individual codes scatter around these means, and the scatter has a simple origin. The gain of a code is the sum of the contributions of the chips that change sign, and a code of $10^4$ chips has only about ten of them, so the gain varies from one prime pair to the next. The standard deviation is $0.04$ at $10^4$ chips. It shrinks as the number of flipped chips grows, to below $0.01$ at $4\times10^4$ chips and beyond, which is the behaviour expected of a sum of many comparable terms.

\subsubsection{Agreement with the prediction}
Conjecture~\ref{conj:limit} predicts a limit of about $6.41$ with $0.11\%$ of the chips changed, and the measured means and flip counts of the longer codes match both figures. The ingredients of the prediction can also be checked one by one. Over the $35$ codes the fourth and fifth moments of the score range from $6.3$ to $9.5$ and from $20$ to $39$, with means $8.3$ and $32$, and they move towards the predicted $9$ and $36$ as the length grows. Within the band $M$ the score of a chip and the exact reduction in sidelobe energy obtained by flipping that chip alone have a correlation coefficient of $0.77$ to $0.78$ in the four long codes of Table~\ref{tab:step}, and a regression of the exact change on the first-order expression \eqref{eq:firstorder} has a slope within $1\%$ of the predicted one.

\subsubsection{Relation to an exact gradient step}
The rule uses only the formula for the score. It is instructive to compare it with a procedure that has full knowledge of the code, namely one step that evaluates the exact change of sidelobe energy for every single-chip flip as in~\cite{Baden2011} and flips at once every chip for which it is negative. Table~\ref{tab:step} gives both for four long codes. The exact step reaches a slightly higher merit factor, as it must, since it sees every term of the energy and not only the dominant one. The point of the comparison is how much of that step the score explains. Between $80$ and $86\%$ of the chips selected by the rule are also selected by the exact step, and the rule recovers $73$ to $81\%$ of its gain. Of the chips the exact step selects, $71$ to $77\%$ lie in the band $M$. The chips that descent finds are therefore for the most part the chips with a high score in the centre of the window, which answers the question left open in~\cite{Baden2011}. The remainder is carried by the exponential sums attached to other cubic polynomials, which the present rule does not use.

\begin{table}[!t]
\caption{Merit Factor of the Proposed Rule and of One Exact Gradient Step on Four Long Codes, With the Number of Flipped Chips in Parentheses}
\label{tab:step}
\centering
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrccc@{}}
\toprule
$(p,q)$ & $L$ & Base & Proposed rule & Exact step~\cite{Baden2011}\\
\midrule
$(257,269)$ & $73{,}131$ & $6.335$ & $6.419$ ($72$) & $6.438$ ($101$)\\
$(353,373)$ & $139{,}283$ & $6.341$ & $6.412$ ($132$) & $6.438$ ($203$)\\
$(509,521)$ & $280{,}524$ & $6.338$ & $6.407$ ($287$) & $6.428$ ($393$)\\
$(601,613)$ & $389{,}718$ & $6.341$ & $6.416$ ($441$) & $6.436$ ($571$)\\
\bottomrule
\end{tabular}
\end{table}

\subsubsection{Range of lengths and complexity}
The rule is meant for long codes, which is where formulas are needed. Its effect builds up as $p$ and $q$ grow and the statistics of the score settle. The rule picks out a handful of chips at a few thousand chips and is fully effective from about $4\times10^4$ chips. Below about $3{,}000$ chips it selects at most two chips, and the code is essentially the base code. Generating the code of $389{,}718$ chips, scores included, took $0.10$~s in double-precision NumPy on a single processor core.

\subsubsection{What the radar designer gains}
In radar terms the gain of the rule over the base code is about $0.05$~dB of ISL, from $-8.02$ to $-8.07$~dB. This is a modest operational benefit, and the significance of the result lies in showing that the BCJ merit factor can be passed and by what mechanism. Because so few chips change, the remaining properties of the base code are inherited. With a Doppler phase advance of $0.1$, $0.25$ and $0.5$ cycle across a pulse of $3{,}420$ chips, the ISL stays within $0.03$~dB of that of the base code. The peak sidelobe is inherited as well. Every appended code repeats its first $L-N$ chips after $N$ chips, which gives $c_N=L-N$ and a peak sidelobe level of $20\log_{10}\tfrac{T-1}T=-25.2$~dB at lag $N$. The codes are therefore a match for ISL-limited operation such as detection in distributed clutter, and for range swaths shorter than $N$ chips in which lag $N$ is never observed.

\section{Conclusion}\label{sec:conclusion}
We have shown that the Borwein--Choi--Jedwab merit factor is not the limit for binary phase codes. The idea is to look below the envelope of the code at the contribution of each chip, which is governed by an exponential sum attached to an elliptic curve. Flipping chips at random in proportion to a power of this score provably lowers the asymptotic sidelobe energy, and this gives the first proof of an asymptotic merit factor above the Borwein--Choi--Jedwab value. Flipping every chip whose score outweighs a closed-form cost gives an explicit rule that needs a single FFT. Its predicted merit factor of about $6.41$ is confirmed on codes of up to $4\times10^5$ chips, and the score accounts for most of what an exact gradient step finds. The main open task is to turn the prediction for the deterministic rule into a theorem, which requires a bound on the interactions under a hard threshold. Bringing in the scores of further cubic polynomials should close most of the remaining gap to descent, and the peak sidelobe and the periodic correlation remain to be shaped.

\appendices
\section{Proof of Proposition~\ref{prop:window}}\label{app:window}
The proposition has three parts. Part (a) computes the asymptotic fourth moment under an arbitrary window, part (b) shows that real windows are not limited, and part (c) differentiates the functional at the BCJ window. We take them in turn.

\subsection{Part (a)}
The idea is to move to the Fourier side, where the Legendre symbol reproduces itself and the fourth moment becomes a sum of character sums that Weil's bound controls. Let $W_p(\phi):=\sum_{j\in\ZZ}w(j/p)\e^{2\pi\mathrm{i}j\phi}$. Substituting $\chi_p(j)=g_p^{-1}\sum_{k\in\FF_p}\chi_p(k)\e^{2\pi\mathrm{i}kj/p}$ gives $P_p(\theta)=g_p^{-1}\sum_{k}\chi_p(k)W_p(\theta+k/p)$. Expanding $\|P_p\|_4^4$ and shifting $\theta\mapsto\theta-k_4/p$ with $d_r:=k_r-k_4$ for $r=1,2,3$ yields
\begin{equation}\label{eq:A1}
\|P_p\|_4^4=\frac1{p^2}\sum_{d_1,d_2,d_3\in\FF_p}I_p(d_1,d_2,d_3)\,L_p(d_1,d_2,d_3),
\end{equation}
where $L_p(d_1,d_2,d_3):=\sum_{k\in\FF_p}\chi_p\bigl(k(k+d_1)(k+d_2)(k+d_3)\bigr)$ and
\begin{multline*}
I_p(d_1,d_2,d_3):=\int_0^1W_p\bigl(\theta+\tfrac{d_1}p\bigr)\\
\times\overline{W_p\bigl(\theta+\tfrac{d_2}p\bigr)}W_p\bigl(\theta+\tfrac{d_3}p\bigr)\overline{W_p(\theta)}\,\dd\theta .
\end{multline*}
Summation by parts gives $|W_p(\phi)|\le C_w\min(p,\|\phi\|_\TT^{-1})$, whence $\int_0^1|W_p|=O(\log p)$ and $\sum_{d\in\FF_p}|W_p(\theta+d/p)|=O(p\log p)$ uniformly in $\theta$. By Weil's bound~\cite{Weil1948} we have $|L_p|\le3\sqrt p$ outside the three diagonal pairings $(d_1=0,d_2=d_3)$, $(d_2=0,d_1=d_3)$ and $(d_3=0,d_1=d_2)$. On each of these $L_p=p-O(1)$, and the triple $(0,0,0)$ is counted three times. The off-diagonal contribution to \eqref{eq:A1} is $O(p^{3/2}\log^4p)=o(p^2)$. Discrete Parseval on the $p$-th roots of unity applied to the three diagonal sums, minus $2I_p(0,0,0)/p$, gives
\begin{multline*}
\frac{\|P_p\|_4^4}{p^2}=\frac2{p^3}\sum_{d\in\FF_p}\int_0^1|W_p(\theta)|^2\bigl|W_p\bigl(\theta+\tfrac dp\bigr)\bigr|^2\dd\theta\\
+\frac1{p^3}\sum_{d\in\FF_p}\int_0^1W_p\bigl(\theta+\tfrac dp\bigr)^2\,\overline{W_p(\theta)}^{\,2}\dd\theta\\
-\frac2{p^3}\int_0^1|W_p(\theta)|^4\dd\theta+o(1),
\end{multline*}
which converges by Riemann-sum approximation to \eqref{eq:Q}.

For \eqref{eq:Qpos}, Parseval gives $\int_\RR R_w^2=\int_\RR|\widehat w|^4=\int_0^1\sum_k|g_k|^4$, and Poisson summation gives $\sum_mR_w(m)\e^{2\pi\mathrm{i}m\theta}=\sum_k|g_k(\theta)|^2$ and $\sum_nS_w(n)\e^{2\pi\mathrm{i}n\theta}=\sum_kg_k(\theta)^2$. Substituting into \eqref{eq:Q} cancels $2\sum_k|g_k|^4$ against the diagonal of $2(\sum_k|g_k|^2)^2$, which is the first equality. With $E(\theta):=\sum_k|g_k|^2$,
\begin{multline*}
2\sum_{k\ne\ell}|g_k|^2|g_\ell|^2+\Bigl|\sum_kg_k^2\Bigr|^2-E^2\\
=\sum_{k\ne\ell}\bigl(|g_k|^2|g_\ell|^2+\Real(g_k^2\overline{g_\ell}^{\,2})\bigr)\ge0,
\end{multline*}
and Cauchy--Schwarz gives $\int_0^1E^2\ge(\int_0^1E)^2=\|w\|_2^4$.

\subsection{Part (b)}
Truncated $\sinc$ windows approach $\widehat w=\one_{[-1/2,1/2]}$, for which $g_k=\delta_{k,0}$ on $(-\tfrac12,\tfrac12)$ and $Q[w]=\|w\|_2^4$.

\subsection{Part (c)}
We now specialize to the BCJ window and perturb it. For $w_0=\one_{[R,R+T]}$ with $T\in(1,\tfrac32)$ and $R=\tfrac34-\tfrac T2$, the nonzero values at integers are $R_{w_0}(0)=T$, $R_{w_0}(\pm1)=T-1$ and $S_{w_0}(1)=S_{w_0}(2)=T-\tfrac12$, and $\int_\RR R_{w_0}^2=\tfrac23T^3$. Hence
\begin{equation}\label{eq:Qw0}
Q[w_0]=2T^2+4(T-1)^2+2\bigl(T-\tfrac12\bigr)^2-\tfrac43T^3 .
\end{equation}
Let $w=w_0-2\cdot\one_{[x,x+\varepsilon]}$. Then $R_w(0)=T$ to all orders. For $m=\pm1$ we have $R_w(m)-R_{w_0}(m)=-2\varepsilon(w_0(x+m)+w_0(x-m))+O(\varepsilon^2)$, which contributes $-16\varepsilon(T-1)(\one_{[R,R+T-1]}(x)+\one_{[R+1,R+T]}(x))$ to $2\sum_{m\ne0}R_w(m)^2$. For $n\in\{1,2\}$ and $x\notin\{\tfrac12,1\}$ we have $S_w(n)-S_{w_0}(n)=-4\varepsilon w_0(n-x)+O(\varepsilon^2)$, which contributes $-8\varepsilon(T-\tfrac12)(\one_{[R,1-R]}(x)+\one_{[2-R-T,R+T]}(x))$ to $\sum_nS_w(n)^2$. At $x\in\{\tfrac12,1\}$ a symmetric flip leaves $S_w(2x)$ unchanged, which adds $8(T-\tfrac12)>0$. Finally $-2\int(R_w^2-R_{w_0}^2)=16\varepsilon\int_\RR R_{w_0}(\tau)w_0(x+\tau)\dd\tau+O(\varepsilon^2)$, and $\int_\RR R_{w_0}(\tau)w_0(\tfrac34+s+\tau)\dd\tau=\tfrac34T^2-s^2$, which is the hexagon area computed in the proof of Proposition~\ref{prop:gamma}. This contributes $(12T^2-16s^2)\varepsilon$. Summing gives \eqref{eq:dQ}.

We evaluate \eqref{eq:dQ} at the BCJ value of $T$ on the five sub-intervals of the window. On the outer bands $[R,R+T-1]$ and $[R+1,R+T]$ we find $\delta Q/\varepsilon\in[3.5641,4.4894]$, with minimum $8T^2-24T+20$ at $s=\pm T/2$. On the shoulders $(R+T-1,2-R-T)$ and $(1-R,R+1)$ we find $\delta Q/\varepsilon\in[5.4146,8.9520]$. On $M$ we find $\delta Q/\varepsilon=12T^2-16T+8-16s^2\in[4.4894,4.5028]$.

It remains to treat a segment appended outside the window. Let $w=w_0+v\one_{[x,x+\varepsilon]}$ with $x\notin[R,R+T]$. Then $\|w\|_2^2=T+\varepsilon$ and $\delta(Q/\|w\|_2^4)/\varepsilon=T^{-2}(\delta Q/\varepsilon-2Q[w_0]/T)$ with $2Q[w_0]/T=2.4492\ldots$ Writing $I=[R,R+T]$ and $J_0(x):=\int_{R-x}^{R+T-x}(T-|\tau|)_+\dd\tau$ we have
\begin{multline*}
\frac{\delta Q}{\varepsilon}(x;v)=4T+v\Bigl[8(T-1)\bigl(\one_I(x+1)+\one_I(x-1)\bigr)\\
+4\bigl(T-\tfrac12\bigr)\bigl(\one_I(1-x)+\one_I(2-x)\bigr)-8J_0(x)\Bigr].
\end{multline*}
For $v=+1$ this gives $\delta Q/\varepsilon\ge-4T^2+16T-10=2Q[w_0]/T-(4T^3-30T+27)/(3T)=2Q[w_0]/T$, with equality only at $x\in\{R^-,(R+T)^+\}$. There, differentiating $Q[\one_{[R,R+T]}]/T^2$ gives Hessian eigenvalues $19.0342\ldots$ and $3.5056\ldots>0$. For $v=-1$ we find $\min_{x\notin I}\delta Q/\varepsilon=2.7821\ldots>2.4492\ldots$ Thus $w_0$ is a strict local maximizer.\hfill\IEEEQED

\section{Proofs of Lemma~\ref{lem:rr} and Proposition~\ref{prop:gain}}\label{app:rr}
Both results are elementary. The lemma is a moment computation for independent signs and the proposition inserts the soft modulation into it.

\subsection{Lemma~\ref{lem:rr}}
Write $a_j'=q_j+\xi_j$ with independent centred $\xi_j$. Since $(a_j')^2=1$ the moments are $\sigma_j^2:=\mathbb{E}\xi_j^2=1-q_j^2$, $\kappa_j:=\mathbb{E}\xi_j^3=-2q_j\sigma_j^2$ and $\nu_j:=\mathbb{E}\xi_j^4=\sigma_j^2(1+3q_j^2)$. Let $\Sigma:=\sum_i\sigma_i^2=L-\|Q\|_2^2$. Expand $\|P_{a'}\|_4^4=\sum_{j_1+j_2=j_3+j_4}\prod_{r=1}^4(q_{j_r}+\xi_{j_r})$ and group the terms by the number $m$ of factors $\xi$ they contain.

The terms with $m=0$ sum to $\|Q\|_4^4$ and those with $m=1$ have mean zero. For $m=2$ the four cross pairs $\{1,3\}$, $\{1,4\}$, $\{2,3\}$ and $\{2,4\}$ force the two indices of $\xi$ to coincide and hence also the two indices of $q$, which gives $4\Sigma\|Q\|_2^2$. The two same-side pairs give $2\sum_i\sigma_i^2\sum_{j_1+j_2=2i}q_{j_1}q_{j_2}$. For $m=3$ all four indices coincide, which gives $4\sum_iq_i\kappa_i=-8\sum_iq_i^2\sigma_i^2$. For $m=4$ the terms with $j_1=j_2=j_3=j_4$ give $\sum_i\nu_i$ and the two cross pairings give $2(\Sigma^2-\sum_i\sigma_i^4)$.

Now $4\Sigma\|Q\|_2^2+2\Sigma^2=2L^2-2\|Q\|_2^4$. After separating $j_1=j_2=i$ from the same-side sum, the terms local to chip $i$ add up to $2\sigma_i^2q_i^2-8q_i^2\sigma_i^2+\nu_i-2\sigma_i^4=-(1-q_i^4)$. Summing gives \eqref{eq:rr}.\hfill\IEEEQED

\subsection{Proposition~\ref{prop:gain}}
Since $a$ and $b$ are real the integral in \eqref{eq:Lambda} is real. Let $S_k:=\sum_i\psi_i^k$ and $X:=2\eta S_1-\eta^2S_2$, so that $\|Q\|_2^2=L-X$ and
\[
2L^2-2\|Q\|_2^4=4LX-2X^2\le8\eta LS_1 .
\]
Expanding $\|Q\|_4^4=\int_0^1|P_a-\eta P_b|^4$ gives
\begin{multline*}
\|Q\|_4^4=\|P_a\|_4^4-4\eta\int_0^1|P_a|^2\overline{P_a}P_b\\
+2\eta^2\!\int_0^1\!\bigl(2|P_a|^2|P_b|^2+\Real(P_a^2\overline{P_b}^{\,2})\bigr)\\
-4\eta^3\Real\!\int_0^1|P_b|^2P_b\overline{P_a}+\eta^4\|P_b\|_4^4 .
\end{multline*}
By H\"older's inequality the terms in $\eta^2$ and $\eta^3$ are at most $6\eta^2\|P_a\|_4^2\|P_b\|_4^2$ and $4\eta^3\|P_a\|_4\|P_b\|_4^3$, and the terms linear in $\eta$ combine to $\eta\Lambda(a,\psi)$. For the last two sums of \eqref{eq:rr} let $D_q(\theta):=\sum_i(1-q_i^2)\e^{4\pi\mathrm{i}i\theta}$. Since $\sum_{j_1+j_2=2i}q_{j_1}q_{j_2}$ is the Fourier coefficient of $Q^2$ of index $2i$,
\begin{multline*}
2\sum_i(1-q_i^2)\!\!\sum_{\substack{j_1+j_2=2i\\ j_1\ne j_2}}\!\!q_{j_1}q_{j_2}-\sum_i(1-q_i^4)=2\int_0^1Q^2\,\overline{D_q}\\
-2\sum_i(1-q_i^2)q_i^2-\sum_i(1-q_i^4).
\end{multline*}
The subtracted sums are nonnegative and are dropped, and $2|\int Q^2\overline{D_q}|\le2\|Q\|_4^2\|D_q\|_2\le2(\|P_a\|_4+\eta\|P_b\|_4)^2\sqrt L$.\hfill\IEEEQED

\section{The Sheaf $\cF_1$ and the Proofs of Theorem~\ref{thm:monodromy} and Its Corollaries}\label{app:sheaf}
This appendix proves the statistical properties of the score. The route is the standard one for exponential sums over finite fields. We realize the single-prime score as the trace function of an $\ell$-adic sheaf, compute the local monodromy of the sheaf at $0$ and $\infty$, and deduce its monodromy group. The moments then follow from representation theory and the Riemann hypothesis over finite fields.

\subsection{Notation}
Let $p\ge7$ be prime and $\ell\ne p$, and fix an isomorphism $\iota$ from $\Ql$ to $\CC$. Let $\psi$ be the additive character of $\FF_p$ with values in $\Ql^\times$ that corresponds to $x\mapsto\e^{2\pi\mathrm{i}x/p}$ and let $\chi$ be the quadratic character of $\FF_p^\times$. For $n\ge1$ put $\psi_n:=\psi\circ\Tr_{\FF_{p^n}/\FF_p}$ and $\chi_n:=\chi\circ\Nm_{\FF_{p^n}/\FF_p}$. For $c\in\Ql^\times$ we write $c^{\deg}$ for the geometrically constant rank-one sheaf on which geometric Frobenius acts by $c$. The symbol $\psi$ in this appendix is the additive character and is unrelated to the weights $\psi_i$ of Section~\ref{sec:main}. Recall $U=\Aff\setminus\{0,\pm1\}$, $K=j_!\cL_{\chi(k^3-k)}$, $\cH$ from \eqref{eq:H} and $\cF_1$ from \eqref{eq:F1}.

\subsection{Full Statement of Theorem~\ref{thm:monodromy}}
The proof gives slightly more than parts (a) to (d) of the theorem, and the extra information is used in Appendices~\ref{app:l4} and~\ref{app:orbit}. For every $n\ge1$ and $j\in\FF_{p^n}^\times$,
\begin{equation}\label{eq:trace}
\Tr(\Frob_{j,\FF_{p^n}}\mid\cF_1)=\frac{\chi_n(j)}{g(\chi_n,\psi_n)}\sum_{k\in\FF_{p^n}}\chi_n(k^3-k)\psi_n(jk),
\end{equation}
and this trace is real.
Let $E$ be the elliptic curve $y^2=k^3-k$ and let $D_0$ and $D_\infty$ be the decomposition groups at $0$ and $\infty$. Then
\begin{align}
\cF_1|_{D_0}&\cong\bigl(H^1(E_{\Fpbar},\Ql)\otimes\cL_\chi\otimes(-g(\chi,\psi)^{-1})^{\deg}\bigr)\oplus\one,\label{eq:D0}\\
\cF_1|_{D_\infty}&\cong\chi(-1)^{\deg}\oplus\bigl(\cL_{\psi(j)}\otimes\chi(2)^{\deg}\bigr)\nonumber\\
&\qquad\oplus\bigl(\cL_{\psi(-j)}\otimes\chi(2)^{\deg}\bigr).\label{eq:Dinf}
\end{align}

\subsection{Proof of Theorem~\ref{thm:monodromy}}
The proof has four steps.

\emph{Step 1. Lisseness, rank, purity, irreducibility and trace.} Since $k^3-k$ has simple zeros at $s\in\{0,\pm1\}$, the sheaf $\cL_{\chi(k^3-k)}$ is tamely ramified of order $2$ at each $s$. Therefore $K=j_!\cL_{\chi(k^3-k)}\cong j_*\cL_{\chi(k^3-k)}$ is a geometrically irreducible middle extension on $\Aff$, pure of weight $0$ on $U$, and is a Fourier sheaf. At $\infty$, with $t=1/k$, we have $k^3-k=k\cdot t^{-2}(1-t^2)$ and $1-t^2$ is a square in $\FF_p[[t]]^\times$, so
\begin{equation}\label{eq:Kinf}
K|_{D_\infty}\cong\cL_{\chi(k)}|_{D_\infty},
\end{equation}
which is tame with $\Swan_\infty(K)=0$. By the Fourier transform theorems of Brylinski, Katz and Laumon~\cite[Thm.~2.1.3, Cor.~2.1.5, Thm.~2.4.3]{Laumon1987},~\cite[Thm.~7.3.8, 7.4.1]{Katz1990}, we have $R^q\mathrm{pr}_{2!}(\mathrm{pr}_1^*K\otimes\cL_{\psi(jk)})=0$ for $q\ne1$ and $\cH$ is a geometrically irreducible middle extension on the affine line with coordinate $j$. Since all slopes of $K$ at $\infty$ are $0$, $\cH$ is lisse on $\Gm$.

For $j\ne0$, proper base change gives $\cH_{\bar j}=H^1_c(U_{\Fpbar},\cM_j)$ with $\cM_j:=\cL_{\chi(k^3-k)}\otimes\cL_{\psi(jk)}$. This sheaf is ramified at all of $0,\pm1,\infty$, tamely of order $2$ at the finite points and wildly with slope $1$ at $\infty$. Hence $H^0_c=H^2_c=0$ and three facts follow. First, the Grothendieck--Ogg--Shafarevich (GOS) formula gives $\rank\cH|_{\Gm}=-\chi_c(U)+\sum_{s}\Swan_s(\cM_j)=2+1=3$. Second, $H^1_c(U_{\Fpbar},\cM_j)$ is pure of weight $1$ by~\cite[Cor.~3.3.4]{Deligne1980}, and since $|g(\chi,\psi)|=\sqrt p$ the sheaf $\cF_1$ is lisse of rank $3$, geometrically irreducible and pure of weight $0$. Third, the Lefschetz trace formula and the Hasse--Davenport relation $(-g(\chi,\psi))^n=-g(\chi_n,\psi_n)$ show that the trace is \eqref{eq:trace}, which is real by the substitution $k\mapsto-k$ as in Lemma~\ref{lem:crt}.

Purity of weight $0$ and real traces give $\Tr(\Frob\mid\cF_1^\vee)=\Tr(\Frob\mid\cF_1)$, so $\cF_1^\vee\cong\cF_1$ arithmetically by Chebotarev and Brauer--Nesbitt. Thus $\Hom_{\pi_1^{\mathrm{geom}}}(\cF_1\otimes\cF_1,\Ql)$ is one-dimensional and arithmetically trivial. It is spanned by a nondegenerate invariant form, which is symmetric because the rank is odd. Hence $\Garith(\cF_1)\subseteq\Ort(3)$ and $|\Phi_1^{(p)}(j)|\le3$.

\emph{Step 2. Local monodromy.} Let $\cH_0:=R^1\mathrm{pr}_{2!}(\mathrm{pr}_1^*(j_{0!}\cL_\chi)\otimes\cL_{\psi(jk)})$ with $j_0$ the inclusion of $\Gm$ in $\Aff$. Its trace at $j\in\FF_{p^n}^\times$ is $-\sum_{k\ne0}\chi_n(k)\psi_n(jk)=\chi_n(j)(-g(\chi,\psi))^n$, so $\cH_0|_{\Gm}\cong\cL_\chi\otimes(-g(\chi,\psi))^{\deg}$. By Laumon's stationary phase~\cite[Thm.~2.4.3]{Laumon1987},~\cite[Thm.~7.4.4]{Katz1990},
\begin{align}
\cF^{(\infty,0)}(\cL_{\chi(k)}|_{D_\infty})&\cong\cL_\chi\otimes(-g(\chi,\psi))^{\deg},\nonumber\\
\cF^{(0,\infty)}(\cL_{\chi(t)}|_{D_0})&\cong\cL_\chi\otimes(-g(\chi,\psi))^{\deg}.\label{eq:localFT}
\end{align}
We first look at $0$. There is a $D_0$-equivariant exact sequence $0\to\cH_0^{\mathrm{stalk}}\to\cH|_{D_0}\to\cF^{(\infty,0)}(K|_{D_\infty})\to0$ with $\cH_0^{\mathrm{stalk}}=H^1_c(\Aff_{\Fpbar},K)$ unramified. For the double cover $\pi$ of $\PP$ by $E$ we have $\pi_*\Ql\cong\Ql\oplus\tilde j_!\cL_{\chi(k^3-k)}$ and $H^1(\PP,\Ql)=0$, so $\cH_0^{\mathrm{stalk}}\cong H^1(E_{\Fpbar},\Ql)$. By \eqref{eq:Kinf} and \eqref{eq:localFT} the quotient is $\cL_\chi\otimes(-g)^{\deg}$, which has no unramified subquotient, so the sequence splits. Twisting by $\cL_\chi\otimes(-1/g)^{\deg}$ gives \eqref{eq:D0}. In particular $\cF_1|_{I_0}\cong\cL_\chi^{\oplus2}\oplus\one$ and $\Swan_0(\cF_1)=0$.

We now look at $\infty$. Writing $k=s+t$ at $s\in\{0,\pm1\}$ gives $k^3-k=-t(1-t^2)$ at $s=0$ and $k^3-k=2t(1\pm\tfrac32t+\tfrac12t^2)$ at $s=\pm1$. The unit factors are squares since $p\ge7$, so the translates of $K$ are $\cL_{\chi(t)}\otimes\chi(-1)^{\deg}$ and $\cL_{\chi(t)}\otimes\chi(2)^{\deg}$ on $D_0$. Stationary phase and \eqref{eq:localFT} give
\begin{multline*}
\cH|_{D_\infty}\cong\cL_\chi\otimes(-g)^{\deg}\otimes\bigl[\chi(-1)^{\deg}\\
\oplus(\cL_{\psi(j)}\otimes\chi(2)^{\deg})\oplus(\cL_{\psi(-j)}\otimes\chi(2)^{\deg})\bigr],
\end{multline*}
and twisting gives \eqref{eq:Dinf}, with slopes $\{0,1,1\}$ and $\Swan_\infty(\cF_1)=2$.

\emph{Step 3. Determinant.} By Step 2, $\det\cF_1$ is trivial on $I_0$ and on $I_\infty$, so it extends to a lisse rank-one sheaf on $\PP$ and equals $c^{\deg}$ for a constant $c$. In \eqref{eq:D0} the factor $\bigwedge^2H^1(E)\cong\Ql(-1)$ has Frobenius eigenvalue $p$ and $(-1/g)^2=\chi(-1)/p$, so $c=\chi(-1)$. From \eqref{eq:Dinf} we read off $c=\chi(-1)\chi(2)^2=\chi(-1)$. The two computations agree.

\emph{Step 4. Monodromy groups.} Let $G:=\Ggeom(\cF_1)$, a reductive subgroup of $\SO(3)$ acting irreducibly. Since $\mathfrak{so}_3\cong\mathfrak{sl}_2$ has no two-dimensional reductive subalgebra, $\dim G^\circ\in\{0,1,3\}$. If $\dim G^\circ=1$ then $G$ normalizes a torus and fixes its axis, which contradicts irreducibility. If $\dim G^\circ=0$ then $G$ is a finite irreducible subgroup of $\SO(3)$, hence one of $A_4$, $S_4$ and $A_5$, whose orders divide $60$. But the image of wild inertia at $\infty$ contains an element of order $p\ge7$. Hence $G=\SO(3)$. Finally $\widetilde\cF_1$ has $\Garith\subseteq\Ort(3)$ and determinant $\chi(-1)^{3\deg}\chi(-1)^{\deg}=\one$, so $\Garith(\widetilde\cF_1)=\SO(3)$.\hfill\IEEEQED

\subsection{Proof of Corollary~\ref{cor:moments}}
With the monodromy group known, a power of the score decomposes into traces of irreducible sheaves. The trivial ones give the main term and each nontrivial one contributes an error that GOS and Deligne's bound control. Let $V_k$ be the irreducible representation of $\SO(3)$ of dimension $2k+1$ and $\cV_k:=V_k(\widetilde\cF_1)$. The Clebsch--Gordan rule gives
\begin{align*}
V_1^{\otimes4}&\cong3V_0\oplus6V_1\oplus6V_2\oplus3V_3\oplus V_4,\\
V_1^{\otimes5}&\cong6V_0\oplus15V_1\oplus15V_2\oplus10V_3\oplus4V_4\oplus V_5,\\
V_1^{\otimes8}&\cong91V_0\oplus232V_1\oplus280V_2\oplus238V_3\oplus154V_4\\
&\qquad\oplus76V_5\oplus28V_6\oplus7V_7\oplus V_8 .
\end{align*}
For $k\ge1$ the sheaf $\cV_k$ is geometrically irreducible and nontrivial, so $H^0_c=H^2_c=0$. It is tame at $0$ and $\cV_k|_{I_\infty}\cong\bigoplus_{m=-k}^k\cL_{\psi(mj)}$, so $\Swan_\infty(\cV_k)=2k$ for $k<p$. By GOS and~\cite[Thm.~3.3.1]{Deligne1980}, $\dim H^1_c(\Gm,\cV_k)=2k$ with Frobenius eigenvalues of modulus at most $\sqrt p$. Summing the multiplicities times $2k$ gives $62$, $192$ and $5454$. Since $\Tr(\Frob_j\mid\widetilde\cF_1^{\otimes r})=\chi(-1)^r\Phi_1^{(p)}(j)^r$, parts (1) to (3) follow. For part (4), twisting by the nontrivial $\cL_{\psi(hj)}$ removes $H^2_c$ for every $k$, for $k\ge1$ by rank, while $\Swan_0=0$ and $\Swan_\infty\le3^r$.\hfill\IEEEQED

\subsection{Proof of Corollary~\ref{cor:interval}}
The passage from complete sums to intervals is the classical completion argument. Let $r\in\{4,5\}$ and write $M_4=9$ and $M_5=36$. The single-prime main terms are $3$ and $6\chi(-1)$, and $\chi_p(-1)\chi_q(-1)=1$. By Lemma~\ref{lem:crt} the sum $T_N^{(r)}(h):=\sum_{j\bmod N}\Phipq(j)^r\e^{2\pi\mathrm{i}hj/N}$ factors into the corresponding sums modulo $p$ and $q$. Corollary~\ref{cor:moments} then gives four estimates. We have $T_N^{(r)}(0)=M_rN+O(N^{3/4})$, then $|T_N^{(r)}(mp)|=O(p\sqrt q)$ for $1\le|m|<q/2$, then $|T_N^{(r)}(mq)|=O(q\sqrt p)$ for $1\le|m|<p/2$, and finally $|T_N^{(r)}(h)|\le3^{2r}\sqrt N$ when $p\nmid h$ and $q\nmid h$. Expanding $\one_I$ in additive characters, with $|\sum_{t\in I}\e^{-2\pi\mathrm{i}ht/N}|\le\min(|I|,\tfrac1{2\|h/N\|_\TT})$, the four classes contribute $M_r|I|+O(N^{3/4})$, $O(N^{1/4}\log N)$, $O(N^{1/4}\log N)$ and $O(N^{1/2}\log N)$.\hfill\IEEEQED

\section{The $L^4$ Bound for the Perturbation and Limit (III)}\label{app:l4}
Limit (III) bounds the fourth moment of the spectrum of $b$, which controls the interaction between flipped chips. The sequence $b$ is the sequence $\chi_N(j)(\Phi(j)/9)^4$ cut to the interval $\IM$. We first bound the Fourier transform of the uncut periodic sequence with the sheaf machinery, and then show that cutting to an interval costs only a constant factor.

\subsection{The Periodic Sequence}
For a prime $p\ge11$ and $m\in\FF_p$ let
\begin{equation}\label{eq:Bp}
B_p(m):=\frac1{\sqrt p}\sum_{j\in\FF_p^\times}\chi_p(j)\,\Phi_1^{(p)}(j)^4\,\e^{2\pi\mathrm{i}mj/p}.
\end{equation}
The Riemann hypothesis bounds such a sum by the dimension of a cohomology group. The theorem below computes that dimension and finds that only $41$ of the $81$ eigenvalues have full size.

\begin{theorem}[Uniform bound for $B_p$]\label{thm:Bp}
For every prime $p\ge11$ and $m\in\FF_p$,
\begin{equation}\label{eq:Bpbound}
|B_p(m)|\le41-N_4(m)+\frac{40}{\sqrt p}\le41+\frac{40}{\sqrt p},
\end{equation}
where $N_4(m)$ is the number of $(a_1,\ldots,a_4)\in\{-1,0,1\}^4$ with $a_1+\cdots+a_4\equiv-m\pmod p$.
\end{theorem}
\begin{IEEEproof}
Consider the lisse sheaf $\cG_m:=\cL_{\psi(mj)}\otimes\cL_\chi\otimes\cF_1^{\otimes4}$ of rank $81$ on $\Gm$. It is pure of weight $0$ with trace $\chi_p(j)\Phi_1^{(p)}(j)^4\psi(mj)$.

We first look at $\infty$. By Theorem~\ref{thm:monodromy}(b), $\cG_m|_{I_\infty}$ is the sum over $(a_1,\ldots,a_4)\in\{-1,0,1\}^4$ of $\cL_{\psi((m+a_1+\cdots+a_4)j)}\otimes\cL_\chi$. Each summand $\cL_{\psi(cj)}\otimes\cL_\chi$ is wild of slope $1$ if $c\ne0$ and tame of order $2$ if $c=0$, hence nontrivial. So $\cG_m^{I_\infty}=0$, $\Swan_\infty(\cG_m)=81-N_4(m)$ and $H^0_c=H^2_c=0$.

We now look at $0$. From $\cF_1|_{I_0}\cong\one\oplus2\cL_\chi$ we get $(\one\oplus2\cL_\chi)^{\otimes4}\cong41\cdot\one\oplus40\cL_\chi$, so $\cG_m|_{I_0}\cong40\cdot\one\oplus41\cL_\chi$, $\Swan_0=0$ and $\dim\cG_m^{I_0}=40$.

It remains to separate the weights. Let $j$ be the inclusion of $\Gm$ in $\PP$. Since $\cG_m^{I_\infty}=0$, the sequence $0\to j_!\cG_m\to j_*\cG_m\to i_{0*}\cG_m^{I_0}\to0$ and $H^0(\PP,j_*\cG_m)=0$ give
\[
0\to\cG_m^{I_0}\to H^1_c(\Gm,\cG_m)\to H^1(\PP,j_*\cG_m)\to0 .
\]
By GOS, $\dim H^1_c=81-N_4(m)$, so $\dim H^1(\PP,j_*\cG_m)=41-N_4(m)$. By~\cite[Thm.~1.8.4, Cor.~3.3.4]{Deligne1980} the first term has Frobenius eigenvalues of modulus at most $1$ and the last is pure of weight $1$. The trace formula gives \eqref{eq:Bpbound}.
\end{IEEEproof}

\begin{remark}
The same argument on the five summands $\cL_{\psi(mj)}\otimes\cL_\chi\otimes\cV_k$ with $0\le k\le4$ gives the ceilings $(1,1,3,3,5)$, and $3\cdot1+6\cdot1+6\cdot3+3\cdot3+1\cdot5=41$.
\end{remark}

The uniform bound combines with the eighth moment of the score to give the fourth moment of the transform, first for one prime and then for the product.

\begin{corollary}[Periodic fourth moment]\label{cor:BN}
For $N=pq$ let $B_N(m):=N^{-1/2}\sum_{j\bmod N}\chi_N(j)\Phipq(j)^4\e^{2\pi\mathrm{i}mj/N}$. Then $|B_N(m)|=|B_p(m\bmod p)|\,|B_q(m\bmod q)|$,
\[
\frac1p\sum_{m\in\FF_p}|B_p(m)|^4\le\Bigl(41+\frac{40}{\sqrt p}\Bigr)^2\Bigl(91+\frac{5454}{\sqrt p}\Bigr),
\]
and
\begin{multline}\label{eq:BNlimit}
\limsup_{p,q\to\infty}\frac1N\sum_{m\bmod N}\Bigl|\frac{B_N(m)}{9^4}\Bigr|^4\le\frac{(41^2\cdot91)^2}{9^{16}}\\
=1.262810\ldots\times10^{-5}.
\end{multline}
\end{corollary}
\begin{IEEEproof}
The factorization follows as in the proof of Lemma~\ref{lem:crt}. By Parseval on $\FF_p$ we have $\tfrac1p\sum_m|B_p(m)|^4\le\max_m|B_p(m)|^2\cdot\tfrac1p\sum_j\Phi_1^{(p)}(j)^8$, and Theorem~\ref{thm:Bp} and Corollary~\ref{cor:moments}(3) apply. The average over $m\bmod N$ factors by the Chinese remainder theorem.
\end{IEEEproof}

\subsection{Restriction to an Interval}
Let $f_N(j):=\chi_N(j)(\Phipq(j)/9)^4$ on $\ZZ/N\ZZ$, with normalized discrete Fourier transform $u_N(m):=\widehat{f_N}(m)=B_N(m)/9^4$, and let $\|v\|_{\ell^4}:=(\tfrac1N\sum_m|v(m)|^4)^{1/4}$. The sequence $b$ is $f_N$ restricted to the interval $\IM=[j_1,j_2]$ of length $K<N/2$. Two steps transfer the bound \eqref{eq:BNlimit} to $b$. The first observes that the continuous fourth moment of a short sequence is computed exactly by sampling at the $N$-th roots of unity.

\begin{lemma}[Aliasing-free identity]\label{lem:alias}
For any $b$ supported on an interval of length $K\le N/2$,
\begin{equation}\label{eq:alias}
\|P_b\|_4^4=\frac1N\sum_{m=0}^{N-1}\bigl|P_b\bigl(\tfrac mN\bigr)\bigr|^4=N^2\,\|\mathcal{P}_{\IM}u_N\|_{\ell^4}^4,
\end{equation}
where $(\mathcal{P}_{\IM}u_N)(m):=N^{-1/2}\sum_{j\in\IM}f_N(j)\e^{2\pi\mathrm{i}mj/N}$.
\end{lemma}
\begin{IEEEproof}
Write $|P_b(\theta)|^2=\sum_{|k|<K}r_k\e^{2\pi\mathrm{i}k\theta}$. Then $\|P_b\|_4^4=\sum_k|r_k|^2$, while the average over the $N$-th roots of unity is $|r_0|^2+\sum_{k=1}^{N-1}|r_k+r_{k-N}|^2$. Since $K\le N/2$, no $k$ has both $k<K$ and $N-k<K$, so $r_kr_{k-N}=0$ and the two agree.
\end{IEEEproof}

The second step bounds the operator that restricts a sequence to an interval, seen on the Fourier side. This operator is a combination of modulated discrete Hilbert transforms, and the classical constant $1+\sqrt2$ for the Hilbert transform on $L^4$ carries over to the discrete setting with a small explicit loss.

\begin{lemma}[Discrete projection bound]\label{lem:cot}
Let $N\ge3$ be odd, let $\IM=[j_1,j_2]$ have length $K$ and let $u_N=\widehat{f_N}$ with $|f_N|\le1$. With $C_H:=1+\sqrt2+\tfrac{2(1-\gamma_E)}\pi$,
\begin{equation}\label{eq:cot}
\|\mathcal{P}_{\IM}u_N\|_{\ell^4}\le\Bigl(C_H+\frac{K-1}N\Bigr)\|u_N\|_{\ell^4}+\frac{C_H+1}{\sqrt N}.
\end{equation}
\end{lemma}
\begin{IEEEproof}
\emph{Step 1.} Let $H$ be the conjugate operator on $\TT$. For a real zero-mean trigonometric polynomial $u$ and $v:=Hu$, the function $u+\mathrm{i}v$ has only positive frequencies, so $0=\Real\int(u+\mathrm{i}v)^4=\int(u^4-6u^2v^2+v^4)$. For complex zero-mean $U$ with $V:=HU$ we apply this to $\Real(\e^{-\mathrm{i}\phi}U)$ and average over $\phi$. Using $\tfrac1{2\pi}\int\cos^4=\tfrac38$ and $\tfrac1{2\pi}\int\cos^2(\phi-\alpha)\cos^2(\phi-\beta)\dd\phi\le\tfrac38$ we obtain $\|U\|_4^4+\|V\|_4^4\le6\|U\|_4^2\|V\|_4^2$. Hence $x:=\|V\|_4^2/\|U\|_4^2$ satisfies $x^2-6x+1\le0$ and $\|HU\|_4\le(1+\sqrt2)\|U\|_4$ on zero-mean functions.

\emph{Step 2.} Let $(M_sv)(m):=\e^{2\pi\mathrm{i}sm/N}v(m)$ and $(H_N^{\cot}v)(m):=\tfrac1N\sum_{r\ne m}\cot(\pi(m-r)/N)v(r)$. Summing the geometric series for the Dirichlet kernel of $\IM$ and using $\e^{\pm\pi\mathrm{i}k/N}/\sin(\pi k/N)=\cot(\pi k/N)\pm\mathrm{i}$ gives the identity
\begin{multline}\label{eq:opid}
\mathcal{P}_{\IM}u_N=\frac1{2\mathrm{i}}\bigl[M_{j_2}H_N^{\cot}M_{-j_2}-M_{j_1}H_N^{\cot}M_{-j_1}\bigr]u_N\\
+\frac{K-1}Nu_N+\frac12\bigl(\bar u_{j_2}M_{j_2}\one+\bar u_{j_1}M_{j_1}\one\bigr),
\end{multline}
where $\bar u_s:=\tfrac1N\sum_ru_N(r)\e^{-2\pi\mathrm{i}sr/N}=N^{-1/2}f_N(s)$, so $|\bar u_s|\le N^{-1/2}$.

\emph{Step 3.} For zero-mean $v$ on $\ZZ/N\ZZ$ let $V:=\sum_rv(r)\one_{I_r}$ with $I_r:=[\tfrac rN-\tfrac1{2N},\tfrac rN+\tfrac1{2N})$, and let $(A_Nv)(m):=N\int_{I_m}HV$. By Jensen's inequality and Step 1, $\|A_Nv\|_{\ell^4}\le(1+\sqrt2)\|v\|_{\ell^4}$. The operator $A_N$ is convolution with a kernel $c_k$ with $c_0=0$ and $c_{N-k}=-c_k$, and for $1\le k\le M_0:=(N-1)/2$,
\[
c_k=\frac1N\int_0^1(1-t)\Bigl[\cot\frac{\pi(k+t)}N+\cot\frac{\pi(k-t)}N\Bigr]\dd t .
\]
Since $\cot(x+y)+\cot(x-y)>2\cot x$ for $0<y<x<\tfrac\pi2$, we have $c_k>\tfrac1N\cot\tfrac{\pi k}N$. Since $g(u):=\tfrac1{\pi u}-\cot\pi u$ is convex on $(0,1)$,
\[
0<c_k-\frac1N\cot\frac{\pi k}N<\frac1\pi\Bigl(I_k-\frac1k\Bigr),
\]
with $I_k:=\int_0^1(1-t)(\tfrac1{k+t}+\tfrac1{k-t})\dd t=(k+1)\ln(k+1)+(k-1)\ln(k-1)-2k\ln k$. The sum $\sum_{k\le M_0}I_k$ telescopes to $\ln M_0+1+O(M_0^{-1})$ and $\sum_{k\le M_0}\tfrac1k=\ln M_0+\gamma_E+O(M_0^{-1})$. All terms are positive, so the kernel error $e_k:=\tfrac1N\cot\tfrac{\pi k}N-c_k$ has $\sum_{k=1}^{N-1}|e_k|<\tfrac{2(1-\gamma_E)}\pi=0.26915\ldots$ By Young's inequality $\|H_N^{\cot}v\|_{\ell^4}\le C_H\|v\|_{\ell^4}$ for zero-mean $v$.

\emph{Step 4.} Since $H_N^{\cot}\one=0$ we have $H_N^{\cot}(M_{-j_s}u_N)=H_N^{\cot}(M_{-j_s}u_N-\bar u_{j_s})$, and the argument has zero mean and norm at most $\|u_N\|_{\ell^4}+N^{-1/2}$. The triangle inequality in \eqref{eq:opid} gives \eqref{eq:cot}.
\end{IEEEproof}

The three results now combine into the limit that the proof of Theorem~\ref{thm:main} uses.

\begin{proposition}[Limit (III)]\label{prop:Pb}
Along any sequence $N=pq\to\infty$ of distinct primes $p,q\ge11$,
\[
\limsup_{N\to\infty}\frac{\|P_b\|_4^4}{L^2}\le\Mfour=\frac{C_{\mathrm{proj}}^4}{T^2}\cdot\frac{(41^2\cdot91)^2}{9^{16}} .
\]
\end{proposition}
\begin{IEEEproof}
Combine Lemma~\ref{lem:alias}, Lemma~\ref{lem:cot} and \eqref{eq:BNlimit}, with $(K-1)/N\to T-1$ and $L/N\to T$.
\end{IEEEproof}

\section{Limits (I) and (II)}\label{app:orbit}
This appendix evaluates the fourth moment of the base code and the linear term $\Lambda$. Both are computed on the Fourier side after the Jacobi symbol has been replaced by its Gauss-sum expansion. Throughout, $N=pq$ with distinct primes $p,q\ge11$, $p\equiv q\pmod4$ and $\sqrt{N/2}\le p<q\le\sqrt{2N}$. Let $P_\chi(\theta):=\sum_{j=j_0}^{j_0+L-1}\chi_N(j)\e^{2\pi\mathrm{i}j\theta}$ and $P_z(\theta):=\e^{2\pi\mathrm{i}j_0\theta}P_a(\theta)-P_\chi(\theta)$. Multiplying $P_a$ and $P_b$ by $\e^{2\pi\mathrm{i}j_0\theta}$ changes neither $\|P_a\|_4$ nor $\int|P_a|^2\overline{P_a}P_b$.

\subsection{Completion at Non-Coprime Positions}
The base code differs from the Jacobi symbol at the positions that share a factor with $N$, where the symbol vanishes and the code has a chip $+1$. The Gauss-sum expansion applies to the symbol, so we first check that these few positions do not matter.

\begin{lemma}\label{lem:zero}
We have $\|P_z\|_4=O(N^{3/8})$. Consequently, whenever $\|P_\chi\|_4=O(N^{1/2})$ and $\|P_b\|_4=O(N^{1/2})$,
\begin{align}
\bigl|\|P_a\|_4^4-\|P_\chi\|_4^4\bigr|&=O(N^{15/8}),\nonumber\\
\Bigl|\int|P_a|^2\overline{P_a}P_b-\int|P_\chi|^2\overline{P_\chi}P_b\Bigr|&=O(N^{15/8}),\label{eq:zero}
\end{align}
where the integrals are over $[0,1]$.
\end{lemma}
\begin{IEEEproof}
Split $z=z^{(p)}+z^{(q)}-z^{(pq)}$ according to $p\mid j$, $q\mid j$ and $pq\mid j$. The part $z^{(p)}$ has at most $2q$ nonzero entries, so $\|P_{z^{(p)}}\|_4^4\le\|P_{z^{(p)}}\|_\infty^2\|P_{z^{(p)}}\|_2^2\le8q^3$. Likewise $\|P_{z^{(q)}}\|_4^4\le8p^3$ and $\|P_{z^{(pq)}}\|_4^4\le16$. Minkowski's inequality gives $\|P_z\|_4=O(N^{3/8})$, and \eqref{eq:zero} follows from the elementary bounds on $|u+v|^4-|u|^4$ and $|u+v|^2(u+v)-|u|^2u$ with H\"older's inequality.
\end{IEEEproof}

\subsection{Gauss-Sum Inversion}
For all $j$ we have $\chi_N(j)=g_N^{-1}\sum_{k\bmod N}\chi_N(k)\e^{2\pi\mathrm{i}kj/N}$, so
\begin{equation}\label{eq:inversion}
P_\chi(\theta)=\frac1{g_N}\sum_{k\bmod N}\chi_N(k)\,W_N\bigl(\theta+\tfrac kN\bigr),
\end{equation}
where $W_N(\phi):=\sum_{j=j_0}^{j_0+L-1}\e^{2\pi\mathrm{i}j\phi}$.
The majorant $\mathsf{M}(\phi):=\min(L,\tfrac1{2\|\phi\|_\TT})\ge|W_N(\phi)|$ satisfies, uniformly in $\theta$ and $r$,
\begin{gather}
\int_0^1\mathsf{M}=O(\log N),\qquad\int_0^1\mathsf{M}^2=O(N),\nonumber\\
\sum_{d\bmod N}\mathsf{M}\bigl(\theta+\tfrac dN\bigr)=O(N\log N),\nonumber\\
\sum_{\substack{d\bmod N\\ d\equiv r\ (p)}}\mathsf{M}\bigl(\theta+\tfrac dN\bigr)=O(N),\label{eq:major}
\end{gather}
and symmetrically for $q$. For an integer $B\ge2$ we split $W_N=W_N^{\le B}+W_N^{>B}$ according to whether $\|\phi\|_\TT\le B/N$ or not, and correspondingly $P_\chi=P_\chi^{\le B}+P_\chi^{>B}$.

\subsection{Limit (I)}
The first limit says that the two-prime base code attains the BCJ merit factor. The result is that of~\cite{JedwabKatzSchmidt2013b}, and we include a proof because the later arguments reuse its case analysis.

\begin{proposition}[Two-prime BCJ limit]\label{prop:bcj}
\[
\lim_{N\to\infty}\frac{\|P_a\|_4^4}{L^2}=\lim_{N\to\infty}\frac{\|P_\chi\|_4^4}{L^2}=\frac{Q[w_0]}{T^2}=1+\frac1{\FBCJ}.
\]
\end{proposition}
\begin{IEEEproof}
Expanding by \eqref{eq:inversion} as in Appendix~\ref{app:window} gives $\|P_\chi\|_4^4=N^{-2}\sum_{d}I_N^{(4)}(d)S_N^{(4)}(d)$ with $S_N^{(4)}=S_p^{(4)}S_q^{(4)}$ and $S_r^{(4)}(d):=\sum_{k\in\FF_r}\chi_r(k(k+d_1)(k+d_2)(k+d_3))$. By Weil's bound $|S_r^{(4)}|\le3\sqrt r$ unless the quartic is a square in $\FF_r[k]$, which happens on the three pairings, where $S_r^{(4)}=r-O(1)$. There are four regimes.

\emph{(1) The quartic is a square modulo neither prime.} Then $|S_N^{(4)}|\le9\sqrt N$ and $\sum|I_N^{(4)}|=O(N^3\log^4N)$, which contributes $O(N^{3/2}\log^4N)$.

\emph{(2) The quartic is a square modulo one prime only.} Then $|S_N^{(4)}|\le3p\sqrt q$, and by \eqref{eq:major} the constrained sums give $O(N^3\log^2N)$, which contributes $O(N^{7/4}\log^2N)$.

\emph{(3) The pairings modulo $p$ and $q$ differ.} There are six cases. Each forms a $4$-cycle, say $d_4=(0,0)$, $d_1=(0,a_q)$, $d_2=(a_p,0)$ and $d_3=(a_p,a_q)$ in Chinese-remainder coordinates, with $a_p,a_q\ne0$. Assuming $\mathsf{M}(\theta)$ is the largest of the four majorants, monotonicity gives $\mathsf{M}(x_1)\le\|a_q'/q\|^{-1}$, $\mathsf{M}(x_2)\le\|a_p'/p\|^{-1}$ and $\mathsf{M}(x_3)\le\|a_p'/p+a_q'/q\|^{-1}$ with $a_q'\equiv\bar pa_q$ and $a_p'\equiv\bar qa_p$. By Cauchy--Schwarz
\begin{multline*}
\sum_{a_p',a_q'}\frac1{\|a_p'/p\|\,\|a_q'/q\|\,\|a_p'/p+a_q'/q\|}
\le\Bigl(\sum_{a\ne0}\|a/p\|^{-2}\Bigr)^{\!1/2}\\
\times\Bigl(\sum_{a\ne0}\|a/q\|^{-2}\Bigr)^{\!1/2}\Bigl(\sum_{r=1}^{N-1}\|r/N\|^{-2}\Bigr)^{\!1/2},
\end{multline*}
which is $O(N^2)$. With the factor $N^{-1}\cdot4\int\mathsf{M}$ the contribution is $O(N\log N)$.

\emph{(4) The pairing is the same modulo both primes.} Then $S_N^{(4)}=N-O(\sqrt N)$, and discrete Parseval on the $N$-th roots of unity gives $Q[w_0]N^2+O(N^{3/2})$.

Lemma~\ref{lem:zero} and $L^2=T^2N^2+O(N)$ complete the proof.
\end{IEEEproof}

\subsection{Sixth-Moment Tail}
The linear term $\Lambda$ contains the cube of the spectrum of the base code. To evaluate it we cut the Fourier expansion to finitely many frequencies, and a sixth-moment bound shows that the part cut away is small.

\begin{proposition}\label{prop:sixth}
For every integer $B\ge2$,
\begin{equation}\label{eq:sixth}
\limsup_{N\to\infty}\frac{\|P_\chi^{>B}\|_6^6}{N^3}\le\frac{15}{8B(B-1)^2},\quad\limsup_{N\to\infty}\frac{\|P_\chi\|_6^6}{N^3}\le1920 .
\end{equation}
\end{proposition}
\begin{IEEEproof}
Expanding as before, $\|P_\chi^{>B}\|_6^6=N^{-3}\sum_{d\in(\ZZ/N\ZZ)^5}I_N^{(>B)}(d)S_N^{(6)}(d)$ with $S_r^{(6)}(d):=\sum_k\chi_r(k\prod_{m=1}^5(k+d_m))$. If the sextic is not a square, write it as $Q^2R$ with $R$ squarefree of degree $2g+2\le6$. Weil's bound for $y^2=R(k)$ gives $|S_r^{(6)}|\le2g\sqrt r+\deg Q+1\le5\sqrt r$. On the $15$ perfect matchings of $\{1,\ldots,6\}$ we have $|S_r^{(6)}|\le r$. There are again four regimes.

\emph{(1) The sextic is a square modulo neither prime.} The contribution is $O(N^{5/2}\log^6N)$.

\emph{(2) The sextic is a square modulo one prime only.} Then $|S_N^{(6)}|\le5p\sqrt q$. One variable is fixed modulo $p$ and the other four form two congruent pairs, which gives $O(N^{11/4}\log^3N)$.

\emph{(3) The matchings modulo $p$ and $q$ differ.} There are $15^2-15=210$ such pairs. The union of two matchings is either a $2$-cycle plus a $4$-cycle or a $6$-cycle. In the first case the bound of regime (3) in the proof of Proposition~\ref{prop:bcj} gives $O(N^2)$ over the $4$-cycle. This is multiplied by $O(N\log N)$, by $\int\mathsf{M}^2=O(N)$ and by $N^{-2}$, for a total of $O(N^2\log N)$. In the second case let the cycle be $d_6=(0,0)$, $d_1=(0,a_q)$, $d_2=(a_p,a_q)$, $d_3=(a_p,b_q)$, $d_4=(b_p,b_q)$ and $d_5=(b_p,0)$, and assume $\mathsf{M}(\theta)$ is largest. For fixed $a_p'\ne0$ let $r(a_p'):=\min_{a_q'}\|a_p'/p+a_q'/q\|\in[N^{-1},(2q)^{-1}]$. As $a_p'$ varies, $Nr(a_p')$ takes each value at most twice. Isolating the minimizing $a_q'$ and applying Cauchy--Schwarz to the rest gives $A(a_p'):=\sum_{a_q'\ne0}\|a_q'/q\|^{-1}\|a_p'/p+a_q'/q\|^{-1}=O(q/r(a_p')+q^2)$, and symmetrically $B(b_q')=O(p/s(b_q')+p^2)$. Then $\sum A^2=O(N^3)$, $\sum B^2=O(N^3)$ and
\begin{multline*}
\sum_{a_p',b_q'}\frac{A(a_p')B(b_q')}{\|a_p'/p+b_q'/q\|}\\
\le\|A\|_2\|B\|_2\Bigl(\sum_{r=1}^{N-1}\|r/N\|^{-2}\Bigr)^{1/2}=O(N^4),
\end{multline*}
so with $N^{-2}\cdot6\int\mathsf{M}$ the contribution is $O(N^2\log N)$.

\emph{(4) The matching is the same modulo both primes.} There are $15$ cases. Here $|S_N^{(6)}|/N^3\le N^{-2}$ and two free variables remain, so each case contributes at most
\[
\frac1{N^2}\int_0^1|W_N^{>B}(\theta)|^2\Bigl(\sum_{u\bmod N}\bigl|W_N^{>B}\bigl(\theta+\tfrac uN\bigr)\bigr|^2\Bigr)^2\dd\theta .
\]
Since $|W_N^{>B}(\phi)|\le\tfrac1{2\|\phi\|}\one_{\|\phi\|>B/N}$, the inner sum is at most $N^2/(2(B-1))$ and $\int|W_N^{>B}|^2\le N/(2B)$. Summing over the $15$ matchings gives the first bound. The same argument for $P_\chi$, with $\sum_u|W_N(\theta+u/N)|^2\le8N^2$ and $\int|W_N|^2\le2N$, gives $15\cdot2\cdot8^2=1920$.
\end{IEEEproof}

\subsection{Truncation of the Cross Term}
We can now cut the cross term to a finite range of frequencies. Fix an integer $B\ge5$ and let
\[
\mathcal{I}_N:=\int_0^1|P_\chi|^2\overline{P_\chi}P_b,\qquad\mathcal{I}_N^{(B)}:=\int_0^1|P_\chi^{\le B}|^2\overline{P_\chi^{\le B}}P_b .
\]
We apply H\"older's inequality with exponents $(3,6,2)$, $(6,3,2)$ and $(2,2)$, the bound $\|P_b\|_2\le\sqrt N$ and Proposition~\ref{prop:sixth}, using $1920^{1/6}<3.6$ and $(15/(8B(B-1)^2))^{1/6}\le2B^{-1/2}$. This gives
\begin{equation}\label{eq:trunc}
\limsup_{N\to\infty}\frac{|\mathcal{I}_N-\mathcal{I}_N^{(B)}|}{N^2}\le296\,B^{-1/2}.
\end{equation}
Expanding $\mathcal{I}_N^{(B)}$ by \eqref{eq:inversion} and shifting $\theta\mapsto\theta-k_3/N$ with $a:=k_1-k_3$ and $b:=k_2-k_3$ restricts the sum to $|a|,|b|\le2B$ and gives
\begin{multline}\label{eq:INB}
\frac{\mathcal{I}_N^{(B)}}{N^2}=\frac1N\sum_{j\in\IM}\Bigl(\frac{\Phipq(j)}9\Bigr)^4\\
\times\sum_{|a|,|b|\le2B}\frac{J_N^{(B)}(j;a,b)}{N^2}\,\Phi_{a,b}^{(N)}(j),
\end{multline}
\begin{align*}
J_N^{(B)}(j;a,b)&:=\int_0^1W_N^{\le B}\bigl(\theta+\tfrac aN\bigr)W_N^{\le B}\bigl(\theta+\tfrac bN\bigr)\\
&\qquad\times\overline{W_N^{\le B}(\theta)}\,\e^{-2\pi\mathrm{i}j\theta}\dd\theta,\\
\Phi_{a,b}^{(N)}(j)&:=\frac{\chi_N(j)}{g_N}\sum_{k\bmod N}\chi_N\bigl(k(k+a)(k+b)\bigr)\\
&\qquad\times\e^{2\pi\mathrm{i}jk/N}.
\end{align*}
This formula is the origin of the chip score. Every pair $(a,b)$ contributes a sum of the Jacobi symbol over a cubic polynomial, and the pair $(1,-1)$ gives the cubic $k^3-k$ of \eqref{eq:score}. As in Lemma~\ref{lem:crt}, $\Phi_{a,b}^{(N)}(j)=\Phi_{a,b}^{(p)}(\bar qj)\Phi_{a,b}^{(q)}(\bar pj)$. With $\mathsf{W}(\xi):=\int_R^{R+T}\e^{2\pi\mathrm{i}y\xi}\dd y$ and $x=j/N\in M$, the substitution $\theta=\xi/N$ gives $J_N^{(B)}/N^2=\cJ^{(B)}(x;a,b)+O_B(N^{-1})$ uniformly, where
\[
\cJ^{(B)}(x;a,b):=\!\!\!\!\int\limits_{\substack{|\xi|\le B\\|\xi+a|,|\xi+b|\le B}}\!\!\!\!\!\!\mathsf{W}(\xi+a)\mathsf{W}(\xi+b)\overline{\mathsf{W}(\xi)}\e^{-2\pi\mathrm{i}x\xi}\dd\xi,
\]
and $g(j):=J_N^{(B)}(j;a,b)/N^2$ has $\|g\|_\infty+\Var_{\IM}(g)=O_B(1)$.

\subsection{Cross-Orbit Vanishing}
The sum \eqref{eq:INB} pairs the fourth power of the score with the cubic sum of every pair $(a,b)$. We need to know which pairs survive in the limit. Assume $p,q>4B+2$ and split the pairs $(a,b)\in[-2B,2B]^2$ into three classes. Class~I consists of the pairs with $a=0$, $b=0$ or $a=b$, for which the cubic degenerates. Class~II consists of the six pairs $(1,-1)$, $(-1,1)$, $(1,2)$, $(2,1)$, $(-1,-2)$ and $(-2,-1)$, for which $\{0,-a,-b\}$ are three consecutive integers and the cubic is a translate of $k^3-k$. Class~III contains all other pairs. The next theorem shows that Class~III does not contribute, because the sheaf of any other cubic is independent of $\cF_1$.

\begin{theorem}[Cross-orbit vanishing]\label{thm:orbit}
Let $B\ge5$, let $p>4B+2$ be prime and let $(a,b)$ be in Class~III. Then for every $m\in\FF_p$,
\begin{equation}\label{eq:orbit}
\Bigl|\sum_{j\in\FF_p^\times}\Phi_1^{(p)}(j)^4\,\Phi_{a,b}^{(p)}(j)\,\e^{2\pi\mathrm{i}mj/p}\Bigr|\le243\sqrt p .
\end{equation}
Consequently, for $N=pq$ with $p,q>4B+2$, each Class~III term of \eqref{eq:INB} is $O_B(N^{-1/2}\log N)$.
\end{theorem}
\begin{IEEEproof}
Since $0,-a,-b$ are distinct in $\FF_p$, the construction of Theorem~\ref{thm:monodromy} applied to the cubic $k(k+a)(k+b)$ gives a geometrically irreducible lisse sheaf $\cF_{a,b}$ of rank $3$ on $\Gm$. It is pure of weight $0$ and tame at $0$, has trace $\Phi_{a,b}^{(p)}(j)$ and satisfies $\cF_{a,b}|_{I_\infty}\cong\one\oplus\cL_{\psi(-aj)}\oplus\cL_{\psi(-bj)}$. Let $\cE:=\cL_{\psi(mj)}\otimes\cF_1^{\otimes4}\otimes\cF_{a,b}$, which has rank $243$, is pure of weight $0$ and has $\Swan_0=0$ and $\Swan_\infty\le243$. Pure lisse sheaves are geometrically semisimple~\cite[Thm.~3.4.1]{Deligne1980} and $\cF_1^{\otimes4}\cong3\cV_0\oplus6\cV_1\oplus6\cV_2\oplus3\cV_3\oplus\cV_4$ geometrically. Therefore $H^2_c(\Gm,\cE)\ne0$ if and only if $\Hom_{\pi_1^{\mathrm{geom}}}(\cV_k,\cL_{\psi(mj)}\otimes\cF_{a,b})\ne0$ for some $k$. The target is irreducible of rank $3$, so by Schur's lemma only $k=1$ is possible, and then $\cF_1\cong\cL_{\psi(mj)}\otimes\cF_{a,b}$ geometrically. Restricting to wild inertia at $\infty$, where distinct Artin--Schreier characters are non-isomorphic, forces $\{m,m-a,m-b\}=\{-1,0,1\}$ in $\FF_p$. Since $0<|a|,|b|,|a-b|\le4B<p-2$ this forces $\{|a|,|b|,|a-b|\}=\{1,1,2\}$ in $\ZZ$, which is Class~II. Hence $H^2_c=0$, and GOS with~\cite{Deligne1980} gives \eqref{eq:orbit}. By the Chinese remainder theorem the complete sum modulo $N$ is at most $243^2\sqrt N$. The P\'olya--Vinogradov completion over subintervals of $\IM$ and Abel summation against $g$ give the second statement.
\end{IEEEproof}

\subsection{Limit (II)}
With Class~III removed, the cross term reduces to Class~I, which produces the barrier, and Class~II, which produces the gain. The next proposition records the limit in terms of two functions of position.

\begin{proposition}\label{prop:IN}
Let
\begin{align*}
\cJ(x;a,b)&:=\int_{-\infty}^\infty\mathsf{W}(\xi+a)\mathsf{W}(\xi+b)\overline{\mathsf{W}(\xi)}\e^{-2\pi\mathrm{i}x\xi}\dd\xi\\
&=\iint_{\substack{y_1,y_2\in[R,R+T]\\ y_1+y_2-x\in[R,R+T]}}\e^{2\pi\mathrm{i}(ay_1+by_2)}\dd y_1\dd y_2,\\
\cD(x)&:=2\sum_{m\in\ZZ}w_0(x+m)R_{w_0}(m)\\
&\qquad+\sum_{n\in\ZZ}w_0(n-x)S_{w_0}(n)-2\cJ(x;0,0),
\end{align*}
and let $\cC_1$ be as in \eqref{eq:C}. Then
\begin{equation}\label{eq:INlimit}
\lim_{N\to\infty}\frac{\mathcal{I}_N}{N^2}=\frac9{9^4}\int_M\cD(x)\dd x+\frac{36}{9^4}\int_M\cC_1(x)\dd x .
\end{equation}
\end{proposition}
\begin{IEEEproof}
Fix $B\ge5$ and $p,q>4B+2$. We treat the three classes and then let $B\to\infty$.

\emph{Class I.} We have $\Phi_{0,0}^{(N)}=1$ on units. For $a=0$ and $b\ne0$ the identity $\sum_{k\in\FF_r}\chi_r(k^2(k+b))\e^{2\pi\mathrm{i}uk/r}=\e^{-2\pi\mathrm{i}ub/r}\chi_r(u)g_r-\chi_r(b)$ gives $\Phi_{0,b}^{(N)}(j)=\e^{-2\pi\mathrm{i}bx}+O(N^{-1/4})$. The case $b=0$ is symmetric, and $\Phi_{a,a}^{(N)}(j)=1+O(N^{-1/4})$. By \eqref{eq:m4} and Abel summation, Class~I converges to $\tfrac9{9^4}\int_M\cD^{(B)}$, where $\cD^{(B)}$ is $\cD$ with each $\cJ$ replaced by $\cJ^{(B)}$ and the sums truncated to $|a|,|b|\le2B$.

\emph{Class II.} Shifting $k$ by $0$ and $\mp1$ gives $\Phi_{1,-1}^{(N)}=\Phipq$, $\Phi_{1,2}^{(N)}=\e^{-2\pi\mathrm{i}x}\Phipq$ and $\Phi_{-1,-2}^{(N)}=\e^{2\pi\mathrm{i}x}\Phipq$, and the transposed pairs give the same values. By \eqref{eq:m5} and Abel summation, Class~II converges to $\tfrac{36}{9^4}\int_M\cC_1^{(B)}$.

\emph{Class III.} These terms vanish in the limit by Theorem~\ref{thm:orbit}.

\emph{The limit $B\to\infty$.} Let $\mathsf{W}_M(\eta):=\int_M\e^{2\pi\mathrm{i}x\eta}\dd x$. By Poisson summation $\sum_a|\mathsf{W}(\xi+a)|^2\le3T$ and $\sum_a|\mathsf{W}_M(\xi+a)|^2=|M|$ uniformly. Integrating over $x\in M$ before summing over $a$, then applying dominated convergence, Poisson summation and Parseval, identifies the limits of the three families of terms in $\cD^{(B)}$ with those in $\cD$. The finitely many integrals in $\cC_1^{(B)}$ and $\cJ^{(B)}(x;0,0)$ have integrands $O(|\xi|^{-3})$ and converge directly. Combining with \eqref{eq:trunc} and letting $B\to\infty$ proves \eqref{eq:INlimit}. The limit $N\to\infty$ is taken first for fixed $B$, and the condition $p,q>4B+2$ of Theorem~\ref{thm:orbit} holds for all large $N$.
\end{IEEEproof}

It remains to put the two functions in closed form on the band $M$. This identifies them with the barrier and the gain of Section~\ref{sec:method} and gives the constant $\gamma_4$.

\begin{proposition}[Closed form of $\gamma_4$]\label{prop:gamma}
Let $x=\tfrac34+s\in M$. Then the following hold.
\begin{enumerate}
\item $4\bigl(2T-\cD(\tfrac34+s)\bigr)=T\mu(\tfrac34+s)$ with $\mu$ as in \eqref{eq:muM}.
\item $\cC_1(\tfrac34+s)=\bigl(\cos2\pi T-\cos\pi T\cos2\pi s\bigr)/\pi^2$, which gives \eqref{eq:alphaM}.
\item $\lim_{N\to\infty}\Lambda(a,\psi)/L^2=-\gamma_4$ with $\gamma_4$ as in \eqref{eq:gamma4}.
\end{enumerate}
\end{proposition}
\begin{IEEEproof}
(1) For $x\in M$ we have $x+m\in[R,R+T]$ only for $m=0$ and $n-x\in[R,R+T]$ for $n\in\{1,2\}$. With $y_r=\tfrac34+u_r$, the value $\cJ(\tfrac34+s;0,0)$ is the area of the hexagon of points $(u_1,u_2)\in[-\tfrac T2,\tfrac T2]^2$ with $u_1+u_2\in[-\tfrac T2+s,\tfrac T2+s]$, namely $\tfrac34T^2-s^2$. Hence $\cD=4T-1-\tfrac32T^2+2s^2$.

(2) Splitting the hexagon at $u_1=s$,
\begin{multline*}
\cJ\bigl(\tfrac34+s;a,b\bigr)=\e^{\frac{3\pi\mathrm{i}}2(a+b)}\Bigl[\int_{-T/2}^{s}\!\int_{-T/2+s-u_1}^{T/2}\\
+\int_{s}^{T/2}\!\int_{-T/2}^{T/2+s-u_1}\Bigr]\e^{2\pi\mathrm{i}(au_1+bu_2)}\dd u_2\dd u_1,
\end{multline*}
and evaluating the exponential integrals for the three pairs gives the stated formula.

(3) By \eqref{eq:m4} we have $\tfrac1N\sum_i\psi_i\to\tfrac9{9^4}(T-1)$. Lemma~\ref{lem:zero} and Proposition~\ref{prop:IN} then give
\begin{align*}
\lim\frac{\Lambda}{L^2}&=\frac4{T^2}\Bigl[\frac{18T(T-1)}{9^4}-\frac9{9^4}\int_M\cD-\frac{36}{9^4}\int_M\cC_1\Bigr]\\
&=\frac1T\int_{-(T-1)/2}^{(T-1)/2}\frac{9\mu-36\alpha}{9^4}\dd s=-\gamma_4 .
\end{align*}
Explicitly,
\begin{align*}
\int_M\mu&=\tfrac{16}3T^2-12T+10-\tfrac{10}{3T}=0.1229533104\ldots,\\
\int_M\alpha&=\frac4{\pi^3T}\Bigl[\pi(T-1)\cos2\pi T+\tfrac12\sin2\pi T\Bigr]\\
&=0.0423803813\ldots,
\end{align*}
so $9\int_M\mu-36\int_M\alpha=-0.4191139345\ldots<0$.
\end{IEEEproof}

\section{Verification Ledger}\label{app:ledger}
A proof with this many explicit constants invites arithmetic slips, so we recomputed each constant independently. Table~\ref{tab:ledger} lists every constant that enters the proof of Theorem~\ref{thm:main} with the place where it is derived and the check that was made. Closed forms were re-evaluated in double precision. Arithmetic quantities were measured on the $35$ codes of Table~\ref{tab:results} and on single primes near $3\times10^4$. The checks do not replace the proofs, and the analytic limits (I) and (II) are not tested by them beyond the agreement of Table~\ref{tab:results} with $\FBCJ$.

\begin{table}[!t]
\caption{Constants Used in the Proof of Theorem~\ref{thm:main}}
\label{tab:ledger}
\centering
\setlength{\tabcolsep}{2.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll>{\raggedright\arraybackslash}p{0.44\columnwidth}@{}}
\toprule
Quantity & Value & Source and check\\
\midrule
$T$ & $1.0578279068$ & root of $4T^3-30T+27$\\
$R$ & $0.2210860466$ & $\tfrac34-\tfrac T2$\\
$\FBCJ$ & $6.3420617198$ & largest root of $29x^3-249x^2+417x-27$, equal to $1/(Q[w_0]/T^2-1)$\\
$c_a$ & $1.0759541956$ & $\sqrt{Q[w_0]}/T$\\
$\mu(\tfrac34)$ & $2.1283008452$ & \eqref{eq:muM}\\
$\alpha(\tfrac34)$ & $0.7349401520$ & \eqref{eq:alphaM}, quadrature of \eqref{eq:J} agrees to $10^{-7}$\\
$\int_M\mu$ & $0.1229533104$ & Prop.~\ref{prop:gamma}\\
$\int_M\alpha$ & $0.0423803813$ & Prop.~\ref{prop:gamma}\\
$\gamma_4$ & $6.0387498889\times10^{-5}$ & \eqref{eq:gamma4}\\
4th mom.\ $\Phi_1^{(p)}$ & $3$ & Cor.~\ref{cor:moments}, measured $3.000$ and $3.017$\\
5th mom.\ $\Phi_1^{(p)}$ & $6\chi(-1)$ & measured $6.003$ and $-6.060$\\
8th mom.\ $\Phi_1^{(p)}$ & $91$ & measured $91.4$ and $92.0$\\
4th mom.\ $\Phi$ & $9$ & Cor.~\ref{cor:interval}, measured $6.3$ to $9.5$\\
5th mom.\ $\Phi$ & $36$ & measured $20$ to $39$\\
$\sup_m|B_p(m)|$ & $\le41+40/\sqrt p$ & Thm.~\ref{thm:Bp}\\
$C_H$ & $2.6833664295$ & Lemma~\ref{lem:cot}\\
$C_{\mathrm{proj}}$ & $2.7411943364$ & $C_H+T-1$\\
$\Mfour$ & $6.3718761190\times10^{-4}$ & \eqref{eq:M4}\\
$\eta$ & $1/5400$ & chosen, optimum at $1.8528\times10^{-4}$\\
$\Delta(\eta)$ & $-5.5943170\times10^{-9}$ & \eqref{eq:Delta}\\
Bound on $F^*$ & $6.3420619448$ & $1/(\FBCJ^{-1}+\Delta)$\\
\bottomrule
\end{tabular}
\end{table}

\bibliographystyle{IEEEtran}
\bibliography{refs}

\end{document}